\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Transverse volume contraction on projective suspensions},
 pdfauthor={Nuutti Kuosa},pdfsubject={Foliations and holonomy},
 pdfkeywords={projective suspension, weak hyperbolicity, harmonic measures, compact attractors}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{coordlemma}{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}

\title{Transverse volume contraction\\on projective suspensions}
\author{Nuutti Kuosa}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let a closed manifold carry a suspension with real projective plane
fiber and projective holonomy. We prove that logarithmic separation
of nearby plaques permits a choice of metric for which the transverse
volume contraction field has no proper compact invariant subset of a
leaf attracting a neighborhood in that leaf. The leaf metric and a
positive weight come from the base. There is at most one compact leaf.
The weighted divergence is positive off that leaf and zero on it,
with strict positivity everywhere if the leaf is absent. In base
dimension at least three we can use ordinary Riemannian divergence.
For projectivizations of flat real vector bundles of any rank at least
two we give a criterion for strict positivity everywhere in terms of
invariant probabilities on the fiber. Its proof uses a convex
minimization problem for conditional measures. Finally, an example
shows that an arbitrarily small change of a prescribed base metric can
destroy even local nonnegativity of the ordinary divergence near the
compact leaf.
\end{abstract}

\section{The metric problem}

A suspension has two ways to measure separation across its leaves.
Following a nearby plaque detects the growth of a displacement.
The Jacobian of the same transport measures a change in transverse
volume. In dimension two a large expansion in one direction may
be accompanied by contraction in the other. We ask when separation
nevertheless allows one to control the vector field associated
with transverse volume.

The motivation is Question D.1.1 of Bonatti, Langevin and Possani
in \cite{Langevin}, also recorded in \cite[Problem~4.4]{Hurder}.
They ask about eliminating sinks of an infinitesimal contraction
field by changing the metric. The motivating holomorphic setting
in \cite[\S IV(ii), p.~134]{BLM} uses attracting singular points.
In higher codimension the question
does not give a formula combining the different normal directions.
We specify the field by its volume interpretation and study a
stronger dynamical requirement, the exclusion of proper compact
attracting sets within leaves.

Let $B$ be a closed connected smooth manifold of positive dimension
$d$, let $\Gamma=\pi_1(B)$, and let $V=\R^n$, $n\ge2$.
A homomorphism $\Gamma\to{\rm PGL}(V)$ gives a compact manifold
\[
 M=(\widetilde B\times\PP(V))/\Gamma
\]
with its horizontal foliation $\F$, obtained by keeping the projective
coordinate constant. We use a left diagonal action. Holonomy around
a base loop gives the corresponding fiber map or its inverse,
depending on the identification with deck transformations. All
group elements occur. For $n=3$ each projective matrix has a unique
representative of determinant one, obtained by dividing by the real
cube root of the determinant. Thus in our principal case $M$ is the
projectivization of a flat real vector bundle $E$.

Let $g$ be a smooth Riemannian metric on $B$, and give the leaves
its lift. A normal metric means a smooth metric on $TM/T\F$,
identified with the vertical tangent bundle by the suspension
splitting. Write $\rho$ for its volume density coefficient in a
flat fiber chart. For a smooth positive weight $w$ on $B$ put
\begin{equation}\label{eq:geometry}
 P=-\log\rho,\qquad
 X=\frac{1}{n-1}\nabla_{\F}P,\qquad
 D=\operatorname{div}_{m}\nabla_g,\qquad
 m=w\,d\operatorname{vol}_g .
\end{equation}
We also denote the lifted operator by $D$. We normalize $m$ to a
probability when integrating on the base. A constant factor in $m$
has no effect. Coordinate changes in $P$ add functions constant on
plaques. Thus $X$ is globally defined, and its divergence with
respect to the lift of $m$ is $DP/(n-1)$. This is the normalized
transverse volume contraction field. Every smooth change $P\mapsto
P+u$ with $u$ global is realized by multiplying the normal metric by
$e^{-2u/(n-1)}$. The orthogonal sum with the lifted $g$ gives an
ambient metric. The weight enters the divergence argument only.
The field itself depends on the leaf and normal metrics. All metrics
and weights below are smooth.

\begin{theorem}\label{th:plane}
Let $n=3$. Suppose that the suspension is weakly hyperbolic for
some ambient Riemannian metric in the sense of \eqref{eq:weak}.
There is at most one compact leaf. If present, it is a section.
There exist $g,w$ on $B$ and a normal metric such that
\[
 DP=0\ \text{on the compact leaf if present},\qquad
 DP>0\ \text{everywhere else}.
\]
For $d\ge3$ one may take $w=1$. If there is no compact leaf,
any prescribed pair $g,w$ works with a suitable normal metric.
For the resulting field $X$, no nonempty proper compact invariant
subset of any leaf attracts a neighborhood in that leaf.
\end{theorem}

All compactness and attraction statements within a leaf refer to
its intrinsic topology. We require invariance for all times.
Attraction means that every point of some open neighborhood
eventually stays in every neighborhood of the set. The time need
not be uniform. The whole compact leaf is excluded from consideration
as an attractor in itself.

\begin{lemma}\label{lem:vol}
If $DP\ge0$ on a leaf, then $X$ has no such attractor there.
\end{lemma}
\begin{proof}
The flow $\Phi_t$ is complete on $M$ and preserves each leaf.
Throughout this proof volume is measured with the lift of $m$.
Since the divergence of $X$ for this density is $DP/(n-1)\ge0$,
the flow Jacobian is at least one for $t\ge0$.
If a proper compact set $K$ attracts an open neighborhood $U$,
connectedness gives a compact ball $A\subset U\setminus K$ of
positive volume. Take an open $O\supset K$ with volume of
$O\setminus K$ less than half that of $A$. By dominated convergence
the volume of $A_j=\{x\in A:\Phi_jx\in O\}$ tends to that of $A$ as
the positive integer $j$ tends to infinity. But $\Phi_j A_j$ lies
in $O\setminus K$ since $\Phi_{-j}K=K$. Its volume is at least
that of $A_j$, a contradiction.
\end{proof}

\subsection{Plan of the proof and related work}

Two companion manuscripts address related questions. In
\cite{KuosaI} a common metric eliminates attracting equilibria for
a cone of contraction fields, including the field in
\eqref{eq:geometry}. The stronger exclusion of compact attracting
sets as in Lemma~\ref{lem:vol} is studied in \cite{KuosaII}. There it is achieved
under weak hyperbolicity and transverse conformality with any
prescribed leafwise metric, whereas examples without conformality
prevent it for every metric. Here the fiber geometry permits a
positive result even for certain nonconformal actions. We choose
a lifted leaf metric when a compact leaf is present. For $n\ge4$
we leave the general compact-leaf case open. We do not
settle whether every prescribed leaf metric permits the same
dynamical conclusion. No result from either companion is needed
for our proofs.

For any flat real vector bundle of rank at least two,
Theorem~\ref{th:sign} characterizes strict positivity of $DP$ on
the entire projectivization for a given base operator. The only
obstruction is a monodromy-invariant probability on the projective
fiber. The argument uses harmonic measures in the sense of Garnett
\cite{Ga}. For harmonic measures on suspensions and their relation
to stationary measures see also Alvarez \cite{Alvarez}.
Daniel and Deroin \cite{DD} express a Lyapunov exponent by integrating
a leafwise logarithmic norm derivative and use strong irreducibility
to exclude concentration on subspaces. We pass to a finite cover
and a flat subbundle selected by the harmonic measure itself. On
that subbundle, minimization of an angular Gaussian functional
\cite{Tyler,AMR} turns the sign question into positivity of a
Hessian. This avoids any assumption of strong irreducibility.

For comparison, in discrete time the Furstenberg--Kifer--Hennion
filtration describes growth for fixed vectors in random matrix
products \cite{FK,Hennion,PSS}. For stationary measures in the critical
case see Aoun and Sert \cite{Aoun}. Gorodetski and Kleptsyn
\cite[Theorem~1.6 in the preprint]{GK} bound the expected logarithm
of the maximal volume contraction for random diffeomorphisms under
a condition on pairs of measures. These results suggest another
route to the sign criterion. Consider a symmetric probability
law on the countable monodromy group giving positive mass
to each element, with $\log\max(1,\|A\|,\|A^{-1}\|)$ integrable.
Suppose there is no invariant fiber probability. Let $W$ be the
last nonzero subspace of the filtration and put $r=\dim W$.
It is invariant under the group and $r\ge2$, since an invariant
line would give an invariant point mass.

Apply the cited bound to the singleton family consisting of the
induced law on diffeomorphisms of $\PP(W)$. If almost every map
sent the same probability to the same target, the identity atom
would force the two to coincide. This would give an invariant
probability on the full fiber. For the angular volume the projective
Jacobian formula below gives the log maximal volume contraction
\[
 r\log\|A|_W\|-\log|\det(A|_W)|.
\]
Its absolute value is bounded by $2r\log\max(1,\|A\|,\|A^{-1}\|)$.
Thus both hypotheses hold. Symmetry gives zero mean for the
log absolute determinant, so the bound gives linear growth of
the expected log norm of the restricted products.
Using this argument for the given diffusion would also require
a passage between continuous time and matrix products.
Our contribution here is a direct elliptic proof on the bundle
producing a smooth correction for the specified base operator.
We make no priority claim for the underlying random matrix criterion.

In rank two, the implication from (1) to (2) in
Theorem~\ref{th:sign} also follows from Deroin and Kleptsyn
\cite[Theorems~B and~C and Lemmas~3.1 and~3.4]{DK}.
For the lifted ordinary Laplacian the vertical fibers form a
transverse foliation preserving the operator. An invariant transverse
measure would give an invariant probability on the compact fiber
after normalization. If necessary, pass to the double cover of $B$
corresponding to the subgroup preserving the fiber orientation.
An invariant probability for this subgroup would average over the
two cosets to one for the full group.

The ordinary lifted Laplacian has zero drift and is symmetric
in the sense of \cite{DK}. Thus by Theorem~C of that paper
every ergodic harmonic probability $\mu$ is supported
on a minimal set. Theorem~B and Lemma~3.1 then give
$\lambda(\mu)=-\int DP\,d\mu<0$ since $P=-\log\rho$.
The minimum of $\int DP\,d\mu$ over harmonic probabilities is
attained at an extreme point by compactness and the Krein--Milman
theorem. For $c>0$ below this minimum, Lemma~3.4 applied to $DP-c$
gives a smooth $\psi$ with $DP-D\psi>0$. On a double cover, average
the correction $-\psi$ over the deck group to descend it.
For a weight, lift to $B\times S^1$ with metric
$g+w^2d\theta^2$ and trivial additional monodromy. Its Laplacian
is $D+w^{-2}\partial_\theta^2$, so circle averaging kills the
second term and preserves strict positivity. For the surface case
compare also \cite[Theorem~3.4]{CG}.

For a weakly hyperbolic projective suspension the invariant probability
obstruction occurs precisely when there is a compact leaf. Its
presence forces the integral of $DP$ on that leaf to vanish. Our
problem is then to make $DP$ strictly positive on its complement
without losing smoothness across the leaf. The proof uses a
perturbation of the representation in rank three. The split model at
parameter zero is auxiliary. Under the separation hypothesis the
invariant line has no invariant complement, even on a finite cover.
Two issues arise.
First, a nonnegative function vanishing on the section must have
vanishing first transverse derivative. We obtain the required
correction by varying the base operator in ranks at most two
(Theorem~\ref{th:rank}). Second, extra zeros appear in a limiting
split representation. We remove them by estimates near projective
points and lines, treating equal absolute characters separately.
Theorem~\ref{th:obstacle} exhibits a family in which the first
derivative condition fails for every nearby nonzero value of a
metric parameter.

\section{Separation and the projective action}\label{sec:action}

The path comparisons in \cite[\S D.1]{Langevin} and
\cite[Problem~4.4]{Hurder} motivate the following convention.
We use local projection by shortest normal segments as in
\cite[\S2]{LR}. We make no claim that \eqref{eq:weak} is equivalent
to every interpretation of weak hyperbolicity in those questions.
The proof of Theorem~\ref{th:plane} uses only the expansivity
of the projective action deduced in Lemma~\ref{lem:projection}.

Let $a$ be a smooth ambient metric on the suspension.
For close $x,y$ and a rectifiable path starting at $x$ in its leaf,
project locally onto the plaque through $y$ and continue that
plaque along the path. At each point use the short geodesic normal
to the target plaque. The initial foot is the nearest point of the local target plaque
and need not be $y$.
Let $d_R(x,y)$ be the supremum of these distances along paths of
$a$-length at most $R$, taking both the indicated direction and
the one with $x,y$ interchanged. Stop on first reaching a small
uniform projection radius $r_0$. Thus $d_0$ is the larger of the
two initial projection distances. Weak hyperbolicity for $a$ means
that there exist $A>0$, $0<\varepsilon<r_0$ and $\varepsilon_1>0$
such that
\begin{equation}\label{eq:weak}
 d_a(x,y)<\varepsilon_1,\quad d_0(x,y)>0,\quad
 R\ge A\log\frac{\varepsilon}{d_0(x,y)}
 \quad\Longrightarrow\quad d_R(x,y)\ge\varepsilon .
\end{equation}
One can shrink the threshold to any $0<h<\varepsilon$ by doubling
$A$ and taking $d_a(x,y)<\min(\varepsilon_1,h^2/\varepsilon)$,
since the nearest-point property in the two initial plaques gives
$d_0\le d_a$.

\begin{lemma}\label{lem:projection}
Fix a Riemannian distance on the fiber and a word length on $\Gamma$
for a finite symmetric generating set. If \eqref{eq:weak} holds,
there exist $c,C>0$ such that every two sufficiently close distinct
fiber points at distance $s$ can be separated to distance at least
$c$ by a word of length at most $C(1+|\log s|)$.
In particular the action is expansive.

A sufficient condition for \eqref{eq:weak} to hold for every smooth
ambient metric is that each unit fiber tangent vector be expanded
by some group element by a factor greater than two.
\end{lemma}

\begin{proof}
Use finitely many flat trivializations over smaller base balls with
closures in larger balls, coming from fixed paths from a reference
base point. Use a finite cover with connected nonempty pairwise
intersections whenever the balls overlap, for instance sufficiently
small strongly convex balls. Transition maps on the fiber are drawn
from a finite list of group elements. In these boxes each directed
projection distance is uniformly comparable to the distance of the
two nearby fiber labels. For the upper bound keep the source base
coordinate and change the label. For the lower bound use the bounded
derivative of the label along the short normal segment. Existence,
smoothness and uniqueness of the local foot follow by applying the
inverse function theorem to
\[
  (z,\xi)\longmapsto(\exp_z^a\xi,T(z)),\qquad \xi\perp_a T_z\F ,
\]
where $T$ is the fiber label in a chart. At $(z,0)$ the differential
sends $(v,\eta)$ to $(v+\eta,dT_zv)$. Its kernel is zero since
$\ker dT_z=T_z\F$ and $\eta$ is normal. The dimensions agree.
Compactness, with smaller charts
inside larger ones, gives a common radius $r_0$. On overlaps the
nearby target plaques are identified by the same label transition
as the source, so uniqueness continues the projection as long as
the distances stay small. In particular transporting both labels
over the source base path specifies the correct target plaque
even when the two projected base points differ.

Start in the reference fiber. The projection of a source path
of length $R$ has base length at most a constant times $R$.
By a Lebesgue number for the cover it splits into at most
$C_0(1+R)$ pieces, each lying in a single box. Every partial
transport in our reference coordinates is thus represented by
a word of length at most $C_1(1+R)$. If all such words kept the
labels sufficiently close, both directions of projection would
stay below $\varepsilon/2$. Apply \eqref{eq:weak} with
$d_0$ comparable to $s$. This proves the asserted bound. Pairs
already far apart can use the identity for expansivity.

For the sufficient condition, compactness of the unit tangent
bundle gives finitely many expanding words. Taylor's formula for this finite family
gives $\Lambda>1$ and a uniform small scale below which any
distinct pair has its distance multiplied by at least $\Lambda$
by one of the words. Transport a nearby starting pair of labels
to the reference fiber by the fixed trivializations and connecting
paths. The resulting separation is at least $c_0d_0$ for some
$c_0>0$. Lift successive chosen loops until the separation reaches
a fixed small $h$. This takes at most
$1+\log(h/(c_0d_0))/\log\Lambda$ loops for small starting distances.
The lengths of the lifted paths are uniformly bounded per loop.
All partial transports in this finite collection have bounded
Lipschitz constants. Choose $h$ small enough to stay within the
projection comparisons up to the last step. The final distance
to the continued plaque is at least $c_1h$ for some $c_1>0$.
In particular the total length, including the initial connecting
path, is at most $C_0+C_1\log(1/d_0)$ for fixed $C_0,C_1>0$.
Choose $0<\varepsilon<\min(1,r_0,c_1h)$ and decrease
$\varepsilon_1$ so that $d_0\le\min(\varepsilon^2,\varepsilon/e)$.
Then $\log(1/d_0)\le2\log(\varepsilon/d_0)$ and
$\log(\varepsilon/d_0)\ge1$. Thus $A=C_0+2C_1$ suffices in
\eqref{eq:weak}.
\end{proof}

Here and below expansivity means that any two distinct points can be
separated by some group element to a uniform positive distance.

\begin{lemma}\label{lem:action}
Under \eqref{eq:weak} the projective action preserves a probability
if and only if it has a finite orbit. There is at most one point
with finite orbit and it is fixed by the group.

Suppose such a point corresponds to $L=\R e_0$. Normalize the matrices
to fix $e_0$ and write $Q=V/L$. For any finite-index subgroup the
following statements hold.
\begin{enumerate}
\item No nonzero invariant subspace of $Q$ admits an equivariant
linear lift to $V$.
\item On an invariant subspace of $Q$ of positive dimension on which
the action is by similarities, the positive scale character is
nontrivial.
\item No one-dimensional quotient of $Q$ has character of absolute
value one.
\end{enumerate}
In particular, for $\dim Q=2$ there is no trivial composition factor.
\end{lemma}

\begin{proof}
Every finite-index subgroup still acts expansively, by uniform
continuity of finitely many left coset representatives. This holds
on every invariant compact subset. A map of that subset to itself
commuting with the action and uniformly closer to the identity than
the expansive constant must be the identity. In particular there
can be no invariant direct sum of two nonzero invariant spaces
inside $V$, since one could rescale one summand slightly on the
projectivization of the sum. This reasoning uses only projective
matrices. Two distinct points with finite orbit would give such a
sum on passing to a common stabilizer. This proves uniqueness and
fixedness. The normalized representatives form a homomorphism
by uniqueness. The same direct sum argument with $L$ proves (1).

We recall the measure argument behind Furstenberg's lemma
\cite[Lemma~3.6]{Cornulier}. For any invariant probability take
a subspace of least dimension having positive projective mass.
Distinct translates have null intersections and equal mass, so
the orbit of the subspace is finite. On that subspace its stabilizer
has relatively compact projective image. Indeed, normalize any
sequence of restricted matrices to operator norm one and take a
convergent subsequence. A singular limit would push the normalized
restriction of the probability onto a proper subspace, by dominated
convergence off the null kernel. Invariance precludes this. The
resulting equicontinuity contradicts expansivity unless the subspace
is a line. Conversely, average over a finite orbit.

For (2), suppose the subgroup acts orthogonally on $U$.
Identify its preimage with $\R e_0\oplus U$ by a linear splitting
and use the product norm with $|e_0|=1$. Fix a unit $u\in U$.
For every subgroup element the images of $(0,u)$ and $(t,u)$
have the same unit $U$-component and differ by $t e_0$.
Both norms are at least one, so the sine of the angle between
the image lines is at most $|t|$. Taking $t\ne0$ arbitrarily
small contradicts expansivity on this projective subspace.

Finally a quotient as in (3) gives, on passing to the kernel of its
sign, an invariant nonzero covector $\ell$ on $V$ annihilating $L$.
The maps $I+t e_0\otimes\ell$ commute with this subgroup and violate
expansivity for small nonzero $t$.
\end{proof}

In particular, \eqref{eq:weak} is impossible over a circle.
For a nonscalar representative $H$ of its generator, the maps induced
by $I+tH$ commute with the action and are nontrivial and uniformly
close to the identity for small nonzero $t$, contrary to expansivity.
A scalar generator gives the trivial action.

Leaves are the covers of $B$ corresponding to stabilizers of fiber
points. Compact leaves thus correspond to finite orbits.
\begin{lemma}[Quotient alternatives]\label{lem:alternatives}
Suppose $\dim Q=2$ and $\PP(Q)$ carries an invariant probability.
Either $Q$ is a sum of similarity spaces on a finite regular
cover, or it is a nonsplit extension of two real characters on the
original base. In the first case one may combine summands on which
the positive scale characters coincide.
\end{lemma}
\begin{proof}
Apply the minimum dimension argument in Lemma~\ref{lem:action}
to $Q$, without assuming expansivity on $\PP(Q)$. It gives a
relatively compact projective action or a finite orbit of lines.
In the first case divide each matrix by the square root of the
absolute determinant. The normalized matrices have compact closure
since the normalization leaves a finite covering with two choices
of sign above each projective matrix. Averaging an inner product
over this compact group produces a similarity structure for the
original matrices. In the second case, if the orbit contains two
distinct lines, the kernel of the permutation action on the orbit
fixes both, giving the required splitting on a finite regular cover.
If the orbit is a singleton, its line either has an invariant
complement or gives the stated extension. Equal positive scales
permit an orthogonal direct sum. Finally, a splitting of an extension
over a finite-index subgroup would give a splitting over the full
group by averaging the translates of an equivariant right inverse
of the quotient map over the finite coset space.
\end{proof}

\section{A sign criterion on projective bundles}\label{sec:sign}

\begin{theorem}\label{th:sign}
Let \(E\) be a flat real vector bundle of rank \(n\ge2\) over a closed
connected manifold \(B\). Fix any smooth metric \(g\) and smooth positive
probability density \(m=w\,d\operatorname{vol}_g\) on \(B\), and lift
\(D=\operatorname{div}_m\nabla_g\) to \(M=\PP(E)\). Let \(P\) be the
negative logarithm of a smooth positive transverse density in flat
coordinates. The following conditions are equivalent.
\begin{enumerate}
\item Projective monodromy preserves no probability measure on the fiber.
\item There is a smooth \(u\) on \(M\) with \(D(P+u)>0\) everywhere.
\item There is a smooth log-homogeneous function \(F\) on the complement
of the zero section in \(E\) with \(DF>0\) everywhere. Here
\(F(x,av)=F(x,v)+\log|a|\) for \(a\in\R\setminus\{0\}\), and \(D\)
acts with \(v\) flat.
\end{enumerate}
\end{theorem}

In particular, for \(M=\PP(E)\) under \eqref{eq:weak}, absence of a
finite projective orbit suffices for (2) in every rank \(n\ge2\), by
Lemma~\ref{lem:action}. The sign criterion itself requires no
weak hyperbolicity.

For a smooth bundle metric, write \(F_0(x,v)=\log\|v\|_x\) and let \(R\)
be the logarithm of its volume density in a flat frame. We can use the
induced angular density on \(\PP(E)\) since changing transverse density
adds a global smooth function to \(P\). Then
\begin{equation}\label{eq:angular}
 DP=nDF_0-DR .
\end{equation}
Indeed, for a linear map \(A\) between Euclidean fibers the projective
Jacobian at a unit representative \(v\) is
\(|\det A|/\|Av\|^n\). Project the images of an orthonormal basis of
\(v^\perp\) onto \((Av)^\perp\) and divide each by \(\|Av\|\) to get
this formula. Apply it to flat transport. Changes of flat frame add
constants to \(R\), so \(\nabla_g R\) is global and \(\int_B DR\,dm=0\).
Solving \(Da=-DR/n\) on \(B\) and multiplying lengths by \(e^a\)
arranges \(DR=0\). Conditions (2) and (3) are now equivalent via
\(F=F_0+u/n\) for the angular density.

An invariant probability on the fiber gives a measure on \(M\)
locally equal to the product of \(m\) and this parallel family of
probabilities. The integral of the leafwise \(m\)-divergence of
any smooth tangent field is zero, by a partition of unity and
integration on plaques. This applies to the gradient of \(P+u\)
since its plaque derivatives are global. Thus (2) implies (1).

We prove the remaining implication by choosing an auxiliary inner
product adapted to each extreme harmonic probability. The method uses
the logarithmic norm integral familiar from the study of flat bundles
\cite[Proposition~2.13 in the preprint]{DD}. We give a direct elliptic
argument for its sign.

\subsection{Reduction to a fiber measure charging no proper subspace}

We work directly with the weighted operator and need no transfer of
a harmonic measure theorem for the ordinary Laplacian.
Call a probability \(\mu\) on \(M\) harmonic if
\(\int Df\,d\mu=0\) for every \(f\in C^\infty(M)\). Its projection
to \(B\) is \(m\). Indeed its distributional density relative to \(m\)
is \(D\)-harmonic by formal self-adjointness, hence smooth by
elliptic regularity and constant by compactness.

In a flat trivialization over a connected coordinate ball, the
conditional probabilities have the form
\[
 d\kappa_x([v])=h(x,[v])\,d\sigma([v]),\qquad D_x h=0,\qquad h>0 .
\]
To see this, disintegrate the restriction of \(\mu\) over the
projective coordinate with marginal \(\sigma\) of total mass \(m(U)\),
where \(U\) is the chosen ball. Test against products
of a compactly supported base test and a smooth fiber test.
For each compact set in a countable compact exhaustion of \(U\),
choose a countable \(C^2\)-dense family of smooth tests supported
there. On a common \(\sigma\)-conull set, the conditional base
measure annihilates \(D_x\phi\) for every test in these families,
hence for every \(\phi\in C_c^\infty(U)\) by uniform convergence
of \(D_x\phi\) under this approximation. Its distributional density
\(h\) relative to \(m\) thus satisfies \(D_xh=0\). It is smooth
and strictly positive by elliptic regularity and the strong maximum
principle. Since \(\int_U h\,dm=1\), Harnack's inequality
\cite{Moser} gives \(\sup_W h\le C_W\inf_W h\le C_W/m(W)\)
on each ball \(W\) compactly contained in \(U\). Interior estimates
then bound every fixed order of the base derivatives uniformly in
\([v]\) on smaller balls. For joint measurability, mollify
the conditional base measures in local coordinates and divide by
the smooth coordinate density of \(m\). The mollifications are
measurable in the parameter and smooth in the base variable. On
the common conull set they converge locally to \(h\), with all
base derivatives. For each \(k\), the uniform bounds through
order \(k+1\) on smaller balls allow differentiation to order \(k\)
in \(L^1(\sigma)\) by Taylor's formula. Hence \(x\mapsto\kappa_x\)
is smooth into the Banach space of finite signed measures with
the total variation norm, since the map \(u\mapsto u\sigma\)
from \(L^1(\sigma)\) is isometric. The laws have mass one at
every point and agree under flat coordinate changes everywhere
by continuity. In particular the laws at any two points in
a flat ball are equivalent and the mass of each fixed Borel set varies
harmonically.

Suppose (1) holds and \(\mu\) is extreme among harmonic probabilities.
We adapt the minimal-subspace argument of
\cite[Lemma~2.15 in the preprint]{DD}. Let \(r\) be the least dimension
of a linear subspace \(U\) with \(\kappa_x(\PP(U))>0\), including the
whole fiber as a possibility. Parallel transport preserves positivity
of mass, so \(r\) is independent of \(x\). Transport one such \(U\)
along all paths. At each point distinct resulting \(r\)-planes intersect
in projective measure zero by minimality, so the family is at most
countable. Locally it has constant labels \(U_j\) and the functions
\(p_j(x)=\kappa_x(\PP(U_j))\) are positive harmonic with
\(\sum_j p_j\le1\). The function \(\sum_j p_j^2\) is global since
changes of chart permute the family. On smaller balls Harnack's
inequality and interior estimates bound the \(C^2\)-norm of each
\(p_j\) by a constant times its value at a common interior point.
Thus
\[
 D\sum_j p_j^2=2\sum_j|\nabla_g p_j|^2 .
\]
Integration on \(B\) shows that the masses are constant under
transport. They are all equal by the choice of a single orbit, which
must therefore be finite, of size \(k\). In particular \(r\ge2\)
since a finite orbit of lines would give an invariant probability.

The union of these projectivized subspaces carries full \(\mu\)-mass.
Indeed restriction to it and to its complement preserves the harmonic
equations by the local density description and a partition of unity.
Extremality gives the assertion. Each mass is thus \(1/k\).
On the connected \(k\)-sheeted cover \(\widehat B\) parametrizing the
choices of \(U_j\), they define a flat rank-\(r\) subbundle \(S\) of
the pullback of \(E\). Use the normalized lift \(\widehat m\) of \(m\)
and the conditional laws \(\widehat\kappa_x=k\kappa_x|_{\PP(U_j)}\)
on the corresponding sheets. The resulting probability
\(\widehat\mu\) on \(\PP(S)\) is harmonic by the same local argument
and projects to \(\mu\). No \(\widehat\kappa_x\) charges a proper
projective subspace. Monodromy of \(S\) preserves no projective
probability, since transporting one to all \(k\) sheets and averaging
would contradict (1).

\subsection{An adapted metric and the strict sign}

In a flat frame of \(S\), consider the positive definite matrices \(G\)
of determinant one and define
\[
 \Psi_x(G)=\int_{\PP(S_x)}\log|v|_G\,d\widehat\kappa_x([v]),
 \qquad |v|_G^2=v^{\mathsf T}Gv ,
\]
using Euclidean unit representatives in this frame. This is the
angular Gaussian likelihood minimization, up to scale and the choice
of inverse shape matrix, associated with Tyler's scatter estimator
\cite{Tyler,AMR}. We include the required convexity argument.

For fixed \(x\) the function is proper. Indeed, for any
\(0<\delta<1/r\) there is an \(\varepsilon\in(0,1)\) such that
\(\widehat\kappa_x\{|\langle v,e\rangle|<\varepsilon\}<\delta\)
for every Euclidean unit \(e\). Otherwise a convergent subsequence of
directions would give mass at least \(\delta\) to the limiting
hyperplane. Write \(e^a\), \(a\ge0\), for the largest eigenvalue of
\(G\), with unit eigenvector \(e\). Its smallest eigenvalue is at
least \(e^{-(r-1)a}\). Using the first bound outside the strip and
the second inside gives
\[
 \Psi_x(G)\ge \tfrac12(1-r\delta)a+\log\varepsilon .
\]
Thus a minimum exists. On a curve \(G(t)=G\exp(tA)\), with \(A\)
traceless and self-adjoint for \(G\), the second derivative of
\(\log|v|_{G(t)}\) is half the variance of the eigenvalues \(a_i\)
of \(A\) with weights proportional to \(e^{ta_i}v_i^2\) in a
\(G\)-orthonormal eigenbasis. For \(A\ne0\) the variance vanishes
only on the union of the proper eigenspaces, a null set. Hence
\(\Psi_x\) is strictly convex along these curves, which join any
two matrices in the domain. Its minimum \(G(x)\) is unique and the
Hessian there is positive definite.

In a flat frame, restriction to a fixed projective subspace is
a bounded linear map in total variation. Hence the normalized
laws \(\widehat\kappa_x\) are smooth in that norm. On compact
subsets of the positive definite matrices, all matrix derivatives
of \(\log|v|_G\) are uniformly bounded for Euclidean unit \(v\).
Thus \((x,G)\mapsto\Psi_x(G)\) is jointly smooth. The equation
for its critical point in determinant-one coordinates has the
invertible Hessian as its matrix derivative. The implicit function
theorem and uniqueness give a smooth minimizer \(G(x)\). It
defines a conformal class on \(S\). In fact a flat change of frame acts by congruence
followed by determinant normalization, and changes the objective
only by a term independent of \(G\). Choose any global smooth metric
in this class. Its logarithmic norm in the chosen frame has the form
\[
 F_*(x,v)=\log|v|_{G(x)}+b(x) .
\]
The term \(b\) is locally \(1/r\) times the logarithm of the metric
volume density, so \(\int_{\widehat B}Db\,d\widehat m=0\).

Replacing the transverse density by the angular one leaves
\(\int DP\,d\mu\) unchanged, since the two potentials differ by
a global smooth function. By \eqref{eq:angular}, the projection
identity for \(\widehat\mu\),
and harmonicity applied to the global log ratio of this norm and
the original norm restricted to \(S\),
\[
 \frac1n\int_M DP\,d\mu
 =\int_{\PP(S)}DF_*\,d\widehat\mu .
\]
For the inner integral at a given \(x\), freeze the conditional
law at \(x\) before differentiating in a base variable \(y\).
For a \(g\)-orthonormal basis \(e_1,\ldots,e_{\dim B}\) at \(x\),
the chain rule gives
\begin{align*}
 \int_{\PP(S_x)} DF_*(x,v)\,d\widehat\kappa_x([v])-Db(x)
 &=\left.D_y\bigl[\Psi_x(G(y))\bigr]\right|_{y=x}\\
 &=\sum_i \operatorname{Hess}_{G(x)}\Psi_x
          \bigl(dG_x(e_i),dG_x(e_i)\bigr).
\end{align*}
Here the Hessian is taken on the manifold of positive definite
matrices of determinant one. In local coordinates \(z^a\) on this
manifold the terms involving \(D_y z^a(G(y))\) vanish because
\(\partial_a\Psi_x=0\) at the minimum. The remaining matrix
\((\partial_a\partial_b\Psi_x)\) represents the intrinsic Hessian
there, independently of coordinates. Equivalently, on the full
positive cone one may differentiate the scale-invariant extension
\[
 G\longmapsto
 \int\log|v|_G\,d\widehat\kappa_x([v])-\frac{1}{2r}\log\det G .
\]
Its full differential at \(G(x)\) vanishes in the radial direction
as well as on the determinant-one tangent space.
The right side is nonnegative. If its integral were zero, smoothness
and strict positivity of the Hessian would make \(G(x)\) locally
constant in every flat frame. Projective monodromy of \(S\) would
then preserve the angular probability of this conformal class,
a contradiction. We have proved \(\int DP\,d\mu>0\) for every
extreme harmonic probability.

The last step is related to the separation argument of Deroin
and Kleptsyn \cite[Lemma~3.4 in the preprint]{DK}. Their
Theorem~B concerns a transversely conformal foliation on a minimal
set. The present sign calculation instead uses the conditional
law on a projective subspace and works for a weighted operator.

If \(DP+D C^\infty(M)\) misses the open cone of strictly
positive functions in \(C(M)\), Hahn--Banach separation gives a nonzero
positive functional annihilating \(D C^\infty(M)\) and nonpositive
on \(DP\). By the Riesz representation theorem and normalization
this is a harmonic probability. The minimum of \(\int DP\,d\mu\)
over the nonempty weakly compact convex set of harmonic probabilities
would then be nonpositive and attained at an extreme point by
the Krein--Milman theorem applied to the compact minimizing face. This contradiction proves (2) and
completes the proof of Theorem~\ref{th:sign}.

\section{Choosing the base operator in ranks one and two}
\label{sec:rank}

We need control of the first transverse derivative of a divergence
along a compact leaf. Its correction involves the scalar base operator
acting in flat frames of a vector bundle. The monodromy need not
preserve a fiber metric, so the kernel need not consist of parallel
sections for a fixed choice of the base metric.

For a scalar metric variation involving the symmetric product
of two differentials see Uhlenbeck \cite[pp.~1075--1076]{Uhlenbeck}.
For related metric variation arguments on finite Riemannian
covers see Zelditch \cite[\S2]{Zelditch}. Here the monodromy can
be nonorthogonal and the two kernels in the variation argument
belong to dual bundles. In a different perturbation problem,
Shen \cite[Proposition~1.12 in the preprint]{Shen} varies the
representation near an acyclic unitary one. We keep the
representation fixed.

Fix a smooth positive probability density $m$ on the closed connected
base $B$. For a smooth positive definite symmetric contravariant
tensor $A$ and a flat real bundle $E$ put
\[
 D_{A,E}s=\operatorname{div}_m(A\,ds)
\]
in parallel frames. Here $d$ on sections denotes the flat differential.
The constant transition matrices make this definition intrinsic.
It is the operator $D_E$ for $g=A^{-1}$ and $m=w\,d\operatorname{vol}_g$.
For $w=1$ the complexification of $-D_{A,E}$ agrees in degree zero
with the flat Laplacian of Cappell and Miller
\cite[eqs.~(7.50), (7.52) in the preprint]{CM}. In parallel frames
both act componentwise by the nonnegative scalar Laplacian.

\begin{theorem}\label{th:rank}
Suppose the real monodromy representation of $E$ is nontrivial and
irreducible, of rank one or two. The tensors $A$ for which $D_{A,E}$
is invertible form an open dense set in the smooth topology on
positive definite tensors. The same conclusion holds if $E$ has a
flat filtration whose successive quotients satisfy these hypotheses.
One choice works for any finite list of such bundles. If
$\dim B\ge3$, one can choose an ordinary Laplace--Beltrami operator
acting in flat frames that is invertible on every bundle in the list.
\end{theorem}

\begin{proof}
\emph{Variation at a kernel of minimal dimension.}
Work first with an irreducible bundle. The operator from $H^2(E)$
to $L^2(E)$ is elliptic of index zero. Indeed, it differs by terms
of lower order from a self-adjoint weighted connection Laplacian
for an auxiliary fiber metric. Its transpose for the integral
pairing against $E^*$ with density $m$ is $D_{A,E^*}$, as is seen
by integration by parts in parallel frames. Kernel and dual kernel
elements are smooth by elliptic regularity.

In base dimension one, every $A$ works. Write $B=\R/\mathbb Z$
and $m=\mu\,|dx|$. For a kernel section lifted to $\R$, the flux
$\mu A s'$ is constant in a parallel frame, hence fixed by monodromy.
It must vanish. Then $s$ itself is constant and likewise vanishes.
In particular every ordinary Laplacian on a circle works, by
taking $A=g^{-1}$ and $m$ proportional to $d\operatorname{vol}_g$.

Assume now $\dim B\ge2$.
Invertibility is open. If it is not dense, choose a nonempty open
set of tensors with positive kernel dimension and a tensor $A$ of
minimal kernel dimension in that set. Upper semicontinuity makes
the dimension locally constant there. For any smooth symmetric
contravariant tensor $P$, each $s\in\ker D_{A,E}$ extends to a
differentiable family of kernel elements along $A+\tau P$ for small
$\tau$. Indeed, decompose the domain into the kernel and a closed
complement, and the target into the range and a finite-dimensional
complement at $\tau=0$. The range equation still determines the domain
complement uniquely for small $\tau$. The remaining finite-dimensional
equation vanishes identically since the kernel dimension is unchanged.

Differentiate the kernel equation and pair it with
$t\in\ker D_{A,E^*}$. The term involving the variation of $s$ drops
out. Integrating by parts gives
\[
 \int_B \sum_{i,j}P^{ij}\langle d_i t,d_j s\rangle\,dm=0 .
\]
Since $P$ is arbitrary, for all tangent vectors $X,Y$ at any point,
\begin{equation}\label{eq:rank-pair}
 \langle d_X t,d_Y s\rangle+\langle d_Y t,d_X s\rangle=0 .
\end{equation}
Choose nonzero $s,t$, possible since the index is zero. Neither is
parallel on any open set. On the universal cover, each scalar
component in a parallel frame satisfies the same scalar elliptic
equation, as does each constant affine combination of the components.
Unique continuation \cite{Aronszajn} therefore propagates any local
constant value to the whole cover, which would give an invariant
vector. In rank one,
\eqref{eq:rank-pair} forces $dt=0$ on the nonempty open set where
$ds\ne0$, a contradiction.

\emph{The restriction in rank two.}
We claim that $ds$ is surjective somewhere. Otherwise there is a
chart of constant rank one. Choose a parallel frame so that
$f=s_1$ has nonzero differential and take a coordinate box with
first coordinate $f$. Rank one gives $ds_2|_{\ker df}=0$.
Since each level set of $f$ in the box is connected, we have
$s=(f,\varphi(f))$.
Harmonicity of both components gives $\varphi''(f)A(df,df)=0$.
The resulting affine linear relation extends by unique continuation
over the universal cover. The affine hull of the image of $s$ is then
a line, whose direction is invariant under the monodromy. This
contradicts irreducibility.

Choose a constant nondegenerate alternating form $J$ in a parallel
trivialization on the cover, also viewed as the map $u\mapsto J(u,\cdot)$.
Where $ds$ is onto, \eqref{eq:rank-pair} gives $\ker ds\subset\ker dt$.
The induced map from the fiber to its dual is alternating, hence
$dt=cJ\,ds$ for a smooth scalar $c$ there. Differentiating gives
$dc\wedge ds=0$ componentwise. The two independent differentials
force $dc=0$. On a smaller open set and then, by unique continuation,
on the entire cover,
\[
 t=cJs+b
\]
for constants $c\ne0$ and $b$. If $C_\gamma$ is a monodromy matrix,
equivariance of the two differentials by $C_\gamma$ and $C_\gamma^{-{\mathsf T}}$
at a point of surjectivity gives $C_\gamma^{\mathsf T}JC_\gamma=J$.
Thus $J$ descends, and $b$ is an invariant covector, hence zero.
With $s$ fixed this puts the entire dual kernel in the span of $Js$.
Both kernels must therefore have dimension one.

\emph{Parity.}
The preceding argument has forced monodromy to preserve $J$ under
the assumption of a persistent kernel. No orientability hypothesis
was imposed on the given bundle. Choose a fiber metric with area
form $J$, orienting the fibers by $J$.
Join the flat connection to an oriented metric connection by the
affine segment $\nabla^\tau$ of connections preserving $J$.
On the real Hilbert space $H^1(E)$ consider
\[
 \mathcal B_\tau(u,v)=
 \int_B\sum_{i,j} A^{ij}J(\nabla_i^\tau u,\nabla_j^\tau v)\,dm .
\]
The forms are skew-symmetric. As the connections vary affinely,
the associated bounded operators $H^1(E)\to H^{-1}(E^*)$ are
polynomial of degree at most two in $\tau$, hence norm continuous.
Their principal symbol is, up to sign, $A(\xi,\xi)J$, invertible
for $\xi\ne0$. The elliptic parametrix on a closed manifold thus
gives Fredholmness on these Sobolev spaces. This argument needs
only invertibility of the symbol and uses no coercivity estimate. At the flat endpoint
integration by parts gives exactly $\ker D_{A,E}$ as the kernel.
At the metric endpoint the kernel consists of parallel sections.
Indeed, one may test against the parallel quarter-turn of $u$ to
obtain its Dirichlet energy. The space of parallel sections at this
endpoint has even dimension since the quarter-turn acts on it.

For the general setting of the mod-two index of real skew-adjoint
Fredholm operators see Atiyah and Singer \cite{AS}. We include
the elementary proof of local constancy of the kernel parity here. Use the Riesz identification with the Hilbert space
and split it into the kernel at a fixed parameter and its orthogonal
complement. The complementary block is invertible by skew-adjointness
and closed range, and stays invertible nearby. Eliminating it leaves
a skew-symmetric Schur complement on the fixed finite-dimensional
kernel. Its rank is even and its nullity is the nullity of the full
operator. This proves constancy of parity and rules out dimension
one at the flat endpoint.

\emph{Filtrations and the weight.}
Take the finite intersection of the open dense sets for the successive
quotients. A kernel section projects to zero in the last quotient,
then successively in all the others, so it vanishes. Index zero gives
invertibility, and elliptic regularity gives smooth solutions for
smooth data.

Finally, in dimension $d=\dim B\ge3$, write $m=\mu\,|dp|$ locally
and put $S=\mu A$. The metric
\[
 g=(\det S)^{1/(d-2)}S^{-1}
\]
is intrinsic since it is the unique solution of
$\sqrt{\det g}\,g^{-1}=S$. In flat frames
$\Delta_g=(\mu/\sqrt{\det g})D_{A,E}$. Multiplication by this
positive function preserves invertibility. The map $A\mapsto g$
is a homeomorphism with inverse $g\mapsto\mu^{-1}\sqrt{\det g}\,g^{-1}$.
Thus the metrics giving simultaneous invertibility of the ordinary
Laplacians also form an open dense set. Normalizing the volume
to total mass one does not change the operator.
\end{proof}

\section{Correction at a compact section}\label{sec:local}

Assume that there is a compact leaf. By Lemma~\ref{lem:action} it is
a section \(K=\PP(L)\), where the invariant line \(L\) is fixed
pointwise after normalizing the linear representatives. In the
resulting flat rank-three bundle \(E\) the monodromy has the form
\[
 A_\gamma(s,y)=(s+b_\gamma y,C_\gamma y),\qquad Q=E/L .
\]
We use the chosen generator of \(L\) to identify
\(\operatorname{Hom}(L,Q)\), the vertical tangent bundle along \(K\),
with \(Q\). This identification gives exactly \(C_\gamma\) for the
linear action there.

For families with fixed quotient \(Q\) we choose \(g,w\) on \(B\)
by Theorem~\ref{th:rank} so that \(D_{Q^*}\) is invertible.
Lemma~\ref{lem:action} excludes trivial composition factors.
For a family degenerating to a split quotient we make this choice for
the limiting quotient. The operator on the dual of a direct sum is
the direct sum of the operators on its dual summands. In dimension
at least three we may take \(w\) constant. Throughout the construction
we keep the lifts of \(g\) and \(m=w\,d\operatorname{vol}_g\) fixed.

\subsection{The first transverse derivative}

Consider a smooth family of flat bundles \(E_\tau\), \(0\le\tau<\tau_0\),
as above, with a distinguished parallel generator of \(L\) and
quotients \(Q_\tau\). Identify the underlying smooth bundles over \(B\)
by splittings preserving that generator, without requiring the
splittings to be parallel. The section \(K\) is then fixed. All smooth families here are jointly
smooth up to \(\tau=0\) in the parameter, base point and fiber
coordinates in these identifications. We still
write \(D\) for differentiation along the plaques, keeping vector
coordinates constant in flat frames for the parameter in question.
The resulting operators depend smoothly on \(\tau\), as is seen by
choosing the frames by parallel transport along radii of coordinate
balls.

For a log-homogeneous function \(F_\tau\) on the complement of the zero
section, \(f_\tau=DF_\tau\) is a function on \(\PP(E_\tau)\). To relate
this to volume contraction, choose a bundle metric whose log volume
density \(R_\tau\) in flat frames satisfies \(DR_\tau=0\). Starting
from any bundle metric, \(dR_\tau\) on the base is global since changes
of flat frame add constants to \(R_\tau\). Hence \(DR_\tau\) has mean
zero, and one can add a global solution of the scalar Poisson equation
to \(R_\tau\) by rescaling the metric. The angular density formula
then gives the potential \(P_\tau=3F_\tau-R_\tau\) up to plaque
constants, by adding \(3(F_\tau-\log\|\cdot\|)\) to the angular
potential. In particular \(DP_\tau=3f_\tau\).

\begin{lemma}\label{lem:jet}
Suppose \(D_{Q_0^*}\) is invertible. Let \(F_\tau\) be a smooth
log-homogeneous family, possibly constructed on a fixed finite regular
cover of the base. Write \(K\) also for the lifted section. Assume
\begin{enumerate}
\item \(f_\tau=0\) on \(K\) for all \(\tau\).
\item In a fixed tube about \(K\), \(f_0\ge c|y|^2\) for some \(c>0\),
where \([1:y]\) are coordinates in the smooth splitting and the norm
is auxiliary.
\item On the complement of each fixed neighborhood of \(K\),
\(f_\tau>0\) for all sufficiently small \(\tau>0\).
\end{enumerate}
Then on the original base, for all sufficiently small \(\tau>0\),
one can choose a log-homogeneous function whose \(D\)-image vanishes
on \(K\) and is strictly positive elsewhere.
\end{lemma}

\begin{proof}
If a cover was used, average the functions \(F_\tau\) over its deck
group on the pullback bundle. The average is log-homogeneous and
descends. Deck transformations preserve the lifted metric, density and
flat transport, so averaging commutes with \(D\). Use the pullback
of the smooth splitting on \(B\). The change to the splitting used
on the cover and its inverse fix \(K\) and are uniformly Lipschitz
for small \(\tau\) by compactness and smooth dependence. Thus (2)
persists after shrinking the tube and adjusting \(c\). For (3), the
lift of any fixed neighborhood of \(K\) is deck-invariant and contains
a fixed neighborhood of the lifted section in the other coordinates
for all small \(\tau\). Hence all three conditions pass to the
average. We now work on the original base.

The first vertical derivative \(r_\tau\) of \(f_\tau\) along \(K\)
is a section of \(Q_\tau^*\), with \(r_0=0\) by the minimum at \(K\).
Hence \(r_\tau=O(\tau)\) in every fixed smooth norm. Solve
\[
 D_{Q_\tau^*}u_\tau=-r_\tau .
\]
Fix an integer \(k>2+d/2\). In smooth identifications of the bundles
the operators depend continuously on \(\tau\) in operator norm from
\(H^{k+2}\) to \(H^k\). Invertibility at zero gives uniformly bounded
inverses at this order for small \(\tau\). Elliptic regularity gives
smooth solutions, and the Sobolev embedding \(H^{k+2}\hookrightarrow C^4\)
gives \(u_\tau=O(\tau)\) in \(C^4\).

Add to \(F_\tau\) the pullback from the projectivization of
\[
 U_\tau([1:y])=\chi(y)u_\tau(y),
\]
where a smooth cutoff is one near the section and supported inside
the tube. Extend by zero off the tube. In a flat splitting the same
linear term occurs, since changing the lift of \(Q_\tau\) changes the
coordinate \(y\) only by \(O(|y|^2)\). In flat coordinates \(D\)
therefore takes the linear coefficient of \(U_\tau\) to
\(D_{Q_\tau^*}u_\tau\). The corrected function
\(f_\tau+DU_\tau\) and its first vertical derivative vanish on \(K\).
Its difference from \(f_0\) is \(O(\tau)\) in \(C^2\), hence
\(O(\tau|y|^2)\) in a smaller tube by Taylor's formula. On the fixed
annulus up to the boundary of the tube we use the strictly positive
lower bound for \(f_0\). Beyond the tube the third assumption applies.
\end{proof}

\subsection{Quotient with no invariant projective probability}\label{sec:noprob}

Suppose the action on \(\PP(Q)\) in the model fiber has no invariant
probability. By Theorem~\ref{th:sign} take a smooth log-homogeneous
\(F_Q\) on \(Q\setminus 0\) with \(DF_Q\ge c>0\). We first turn this
strict inequality into a quadratic one.

\begin{lemma}\label{lem:quadratic}
Under this hypothesis there is a smooth positive definite quadratic
form \(T\) on \(Q\) with \(DT\) positive definite in flat frames.
\end{lemma}

\begin{proof}
Put \(S(y)=\exp(2F_Q(y))\). It is homogeneous of degree two and
\(DS\ge 2cS\). Choose a smooth bundle metric \(U_0\) rescaled so that
\[
 S(y)<U_0(y,y)\le C S(y)\qquad(y\ne0).
\]
Solve \(\partial_t U_t=DU_t\) on the bundle of symmetric bilinear
forms with this initial value. This linear system on the closed base
has smooth coefficients and scalar uniformly parabolic principal
part, so it has a smooth solution on every finite time interval.

We claim \(U_t(y,y)>e^{ct}S(y)\) for \(y\ne0\).
The ratio \(U_t(y,y)/S(y)\) is a function on the compact
projectivization, so a first contact would occur at some time and
direction. Extend a representative vector of this direction locally
by flat transport. At contact the scalar difference
\(U_t(y,y)-e^{ct}S(y)\) has nonpositive time derivative and
nonnegative \(D\)-image. Yet applying \(\partial_t-D\) to it gives
\(e^{ct}(DS-cS)>0\). This proves the claim. For \(a\) with
\(e^{ca}>C\), the form \(T=\int_0^a U_t\,dt\) is positive definite
and \(DT=U_a-U_0>0\).
\end{proof}

Scale \(b_\gamma\) to \(\tau b_\gamma\), keeping \(C_\gamma\) fixed.
For \(\tau>0\) this is conjugation by \(\operatorname{diag}(\tau,1,1)\).
At \(\tau=0\) we have the flat direct sum \(L\oplus Q\).
On \(s\ne0\) put
\[
 F_K(s,y)=\log|s|+\frac{T(y,y)}{s^2}.
\]
In this split model \(DF_K=(DT)(y,y)/s^2\). We glue \(F_K\)
near \(K\) to \(F_Q(y)+A\) away from \(K\).
Let \(\theta\) be a smooth convex function obtained by convolving
\(\max(0,t)\) with an even nonnegative smooth probability density
supported in \((-1,1)\). Then \(0\le\theta'\le1\) and
\(\theta(t)=\max(0,t)\) for \(|t|\ge1\). Choose a small tube
\(\|y\|/|s|<r\) using an auxiliary bundle metric. Choose the constant
\(A\) large enough that \(F_Q+A-F_K>1\) on the outer half of this
tube, by compactness of the closed annulus in the projectivization.
Use
\[
 F_0=F_K+\theta(F_Q+A-F_K)
\]
in the punctured tube and \(F_Q+A\) outside. As \(\|y\|/|s|\to0\)
the argument of \(\theta\) tends uniformly to \(-\infty\), so this
extends as \(F_K\) near \(K\). The resulting function is smooth and
log-homogeneous. Off \(K\) in the tube its \(D\)-image is
\[
 (1-\theta')DF_K+\theta'DF_Q+
       \theta''|d_{\F}(F_Q-F_K)|^2>0 .
\]
It thus has the required quadratic lower bound near \(K\) and strict
positivity everywhere else.

Use smooth splittings of the family to keep this same \(F_0\) as
\(F_\tau\), choosing the flat splitting at zero. On \(K\) it still
equals \(\log|s|\) on vectors of \(L\), so \(f_\tau|_K=0\).
Away from any neighborhood of \(K\), compactness gives positivity
for small \(\tau\). Lemma~\ref{lem:jet} applies. Pulling back by the
conjugation gives the desired sign for the original suspension.

\section{Similarity factors in the quotient}\label{sec:models}

It remains to consider a compact section with an invariant
probability on $\PP(Q)$. We work in the two models of
Lemma~\ref{lem:alternatives}. A character here is a homomorphism
on the group of the base being used. Equalities of characters
mean equality on the entire group.

\subsection{Coordinates and choices of centers}

\emph{Split model.}
On a connected finite regular cover if necessary, the quotient
is a direct sum of similarity spaces with actions $C_j=c_j O_j$,
where $c_j>0$ and $O_j$ is orthogonal. Combine blocks with the
same $c_j$ using an orthogonal sum. There is one block of dimension
two or there are two lines. All $c_j$ are nontrivial by
Lemma~\ref{lem:action}. Scale the row $b$ by $\tau$ on the original
base as in Section~\ref{sec:local}. In flat coordinates $(s_0,s_j)$
with $s_j$ the quotient components, use the new coordinates
\[
 x_j=s_j,\qquad x_0=s_0-\tau\sum_j Z_{0j}(p)s_j,\qquad
 Z_{0j}(\gamma p)C_j(\gamma)=Z_{0j}(p)+b_{0j}(\gamma),
\]
where $p\in\widetilde B$ and $b_{0j}$ denotes the corresponding
part of $b$. Thus the $x$ coordinates transform diagonally by
blocks, with $C_0=1$.

\emph{Nonsplit model.}
In the absence of a splitting of the extension of characters in
$Q$, the normalized matrices on the original base are
\[
 \begin{pmatrix}
 1 & b_{01} & b_{02}\\
 0 & a_1 & b_{12}\\
 0 & 0 & a_2
 \end{pmatrix}.
\]
Here and in calculations below the argument $\gamma$ is suppressed.
Set $a_0=1$, $c_i=|a_i|$ and $O_i=a_i/c_i$.
Both $c_1$ and $c_2$ are nontrivial by Lemma~\ref{lem:action}(2),(3).
Replace the off-diagonal entries, in the order $01,12,02$, by
$\lambda b_{01},\mu b_{12},\lambda\mu b_{02}$. For positive
parameters this is conjugation by
$\operatorname{diag}(\lambda\mu,\mu,1)$, and the representation
extends to zero parameters. We take $\lambda=\tau$ and
$\mu=\kappa\tau$, with fixed $\kappa>0$. Use the coordinates
\begin{equation}\label{eq:coords}
 x_2=s_2,\qquad x_1=s_1-\mu Z_{12}s_2,\qquad
 x_0=s_0-\lambda Z_{01}s_1+\lambda\mu Z_{02}s_2 .
\end{equation}
Writing a prime for evaluation at $\gamma p$, prescribe
\[
 Z'_{ij}a_j=a_i Z_{ij}+b_{ij}\quad(ij=01,12),\qquad
 Z'_{02}a_2=Z_{02}-b_{02}+Z'_{01}b_{12}.
\]
These are exactly the equations making $x_i$ transform by $a_i$.
Smooth solutions for the adjacent entries exist by sections of
affine bundles, using a partition of unity. After they have been
chosen, the equation for $Z_{02}$ is again affine and consistent,
by matrix multiplication. More explicitly, the equation for $02$ at $\gamma\beta$
follows by substitution using
\[
 b_{02}(\gamma\beta)=b_{02}(\beta)+b_{01}(\gamma)b_{12}(\beta)
                         + b_{02}(\gamma)a_2(\beta).
\]
The same argument applies to the split
model. In flat differentiation, keeping $s$ fixed, we have
\begin{align}
 dx_1&=-\mu x_2\,dZ_{12},\nonumber\\
 dx_0&=-\lambda x_1\,dZ_{01}
          +\lambda\mu x_2(dZ_{02}-Z_{12}\,dZ_{01}).\label{eq:shear}
\end{align}
The formulas for $Dx_i$ replace $dZ$ by $DZ$ on the right, as
follows directly from \eqref{eq:coords} at fixed $s$.

\emph{Base data.}
Choose the base operator as in Section~\ref{sec:local} for
$Q_0^*$ on the original base. In the split model $Q_0=Q$. In the
nonsplit model $Q_0$ has diagonal entries $a_1,a_2$.
If $c_1\ne c_2$ in the nonsplit model, also impose invertibility
for the line with character $a_1/a_2$, possible simultaneously by
Theorem~\ref{th:rank}. Use normalized lifted densities on any
finite cover.

Choose functions $H_i$ on the universal cover with
\[
 H_i(\gamma p)=H_i(p)-\log c_i(\gamma),\qquad DH_i=0,\qquad
 \alpha_i=dH_i.
\]
Indeed, start with any smooth section for this affine action.
Its differential descends, so the $D$-image has integral zero
and can be removed by solving a scalar Poisson equation.
Take $H_0=0$ and use the same function for equal characters.

\emph{Choice for a term from $j$ to $i$.}
This refers to $Z=Z_{ij}$ for a split block or an adjacent
nonsplit entry. Its linear transformation law on differences is
$(c_i/c_j)$ times an orthogonal action on the space of rows.
Write $h=H_j-H_i$ and $\alpha=dh$. Near the projectivization
of the source block, when $c_i\ne c_j$, choose
\begin{equation}\label{eq:out}
 DZ=2\langle\alpha,dZ\rangle .
\end{equation}
To see existence, minimize $\int e^{-2h}|dZ|^2\,dm$ for the
prescribed affine law. The integrand is global. Variations are
$e^h v$ with $v$ a section of the associated flat orthogonal
bundle. Their quadratic energy is
\[
 \int |dv+\alpha v|^2\,dm
 =\int (|dv|^2+|\alpha|^2|v|^2)\,dm ,
\]
since $Dh=0$. It is coercive on $H^1$ by compactness of the
inclusion into $L^2$. A normalized sequence of vanishing energy
would give a nonzero parallel section annihilated by $\alpha$,
which is not identically zero by its periods. The minimizer exists
by the coercive variational equation, is smooth by elliptic
regularity and satisfies \eqref{eq:out}.

For $Z_{12}$ near the target line $1$ with $c_1\ne c_2$, choose
$DZ_{12}=0$ instead. The $D$-image of any initial choice transforms
by $a_1/a_2$, so our extra invertibility condition gives the
correction. For $c_1=c_2$ use $DZ_{12}=0$ throughout. In this
case minimize the Dirichlet energy of the affine
section given by $\int |dZ_{12}|^2\,dm$. Its quadratic part is
coercive on the orthogonal complement of parallel sections by
the same compactness argument, and variations in parallel directions
have zero derivative.

In the split model $dZ_{0j}$ cannot vanish identically on any
nonzero invariant subspace of its block. Constancy there would
supply an invariant graph $s_0=Z_{0j}s_j$ at parameter one,
contrary to Lemma~\ref{lem:action}(1). In the nonsplit model neither
$dZ_{01}$ nor $dZ_{12}$ vanishes identically, by the same graph
argument for the first and nonsplitting of $Q$ for the second.

\subsection{The initial potential}

Group indices with the same $c_i$ into sets $I$, including
$\{0\}$. Put
\[
 X_i=e^{H_i}x_i,\qquad R^2=\sum_i |X_i|^2,\qquad
 p_I=R^{-2}\sum_{i\in I}|X_i|^2 .
\]
The $X_i$ transform orthogonally. Denote the common differential
within a group by $\alpha_I$. For distinct groups choose smooth
functions $h_{IJ}$ on the base in use satisfying
\[
 Dh_{IJ}=a_{IJ}-|\alpha_I-\alpha_J|^2,\qquad
 a_{IJ}=\int |\alpha_I-\alpha_J|^2\,dm>0.
\]
The strict inequality follows from the periods. Start with the
log-homogeneous function
\begin{equation}\label{eq:potential}
 F=\log R+\delta\sum_{I<J} p_Ip_J h_{IJ},
\end{equation}
where $\delta>0$ is small. At parameter zero call the
projectivization of each group an axis. The axes are disjoint.
One is $K$ and another may be a projective line.

\begin{lemma}\label{lem:axes}
At parameter zero, for every sufficiently small fixed $\delta>0$,
\[
 f_0=DF\ge cW,\qquad W=\sum_{I<J}p_Ip_J,\qquad c>0.
\]
In particular $f_0$ vanishes precisely on the axes and has positive
definite normal Hessian there.
\end{lemma}
\begin{proof}
Write $\bar\alpha=\sum_I p_I\alpha_I$ and
$V=\sum_{I<J}p_Ip_J|\alpha_I-\alpha_J|^2$.
Holding the $x_i$ flat at zero parameter gives
\[
 D\log R=2V,\quad dp_I=2p_I(\alpha_I-\bar\alpha),\quad
 Dp_I=4p_I(|\alpha_I-\bar\alpha|^2-V).
\]
Thus $\sum_I|Dp_I|\le8V$, and expanding the differences in
$dp_I$ and using Cauchy--Schwarz gives
$\sum_I|dp_I|\le4\sqrt{VW}$. The product rule in
\eqref{eq:potential} yields
\[
 f_0\ge 2V+\delta\big((\min a_{IJ})W-CV-C\sqrt{VW}\big).
\]
Absorb the mixed term by Young's inequality, first reserving half
the positive $W$ term, then choosing $\delta$ small. The function
$W$ is comparable to squared normal distance along each axis.
\end{proof}

\paragraph{Using different centers near distinct axes.}
Fix one smooth identification of the family with the smooth bundle
at zero, preserving the generator of $L$. Let $F^{\rm ref}_\tau$ be
\eqref{eq:potential} with one fixed choice of centers. For an axis $A$
other than $K$ use the centers required by the estimates below to
form another potential $F^A_\tau$. The difference
$F^A_\tau-F^{\rm ref}_\tau$ descends to the projectivization, since
both functions acquire the same additive $\log|a|$ under multiplication
by $a\ne0$. At zero the difference vanishes identically since every
choice gives $x=s$. This also holds for the additional corrections
$U^A_\tau$ below, smooth on a tube about $A$.

Take disjoint fixed tubes with closures in the domains of the local
formulas, and smooth cutoffs $\chi_A$ supported in them, equal to one
on smaller tubes. The global potential is
\[
 F^{\rm ref}_\tau+
 \sum_{A\ne K}\chi_A(F^A_\tau-F^{\rm ref}_\tau+U^A_\tau).
\]
Here each summand is extended by zero. On the compact transition
regions $W\ge w_0>0$ at zero parameter. Each expression in parentheses
is $O(|\tau|)$ in $C^2$ there by joint smoothness, for fixed
$\kappa$ when that constant is used. The coefficients of the leafwise
operator in the fixed smooth identification are uniformly bounded
throughout this parameter range. Thus even the terms in which a
derivative hits $\chi_A$ contribute only $O(|\tau|)$, preserving the
positive lower bound furnished by Lemma~\ref{lem:axes} for small
$|\tau|$. The local estimates apply on fixed smaller tubes because
the changes of centers tend uniformly to the identity. Near $K$ the
reference potential is unchanged.

\section{Positivity near the other axes}\label{sec:estimates}

We establish the last hypothesis of Lemma~\ref{lem:jet}.
Constants in local estimates are uniform by using finitely many
relatively compact flat charts and normalized homogeneous
representatives.

\subsection{One term leaving a block}\label{sec:one}

Consider just two blocks $j,i$ with $c_j\ne c_i$ and $i$ a line,
and a term from $j$ to $i$ with parameter $\sigma$. Thus $x_j$
is flat and $dx_i=-\sigma\,dZ\,x_j$, $Dx_i=-\sigma(DZ)x_j$.
Use \eqref{eq:out}. Near the $j$ axis put
\[
 t=e^{H_i-H_j}x_i/|x_j|,\qquad
 \xi=x_j/|x_j|,\qquad B_\xi=e^{H_i-H_j}dZ\,\xi .
\]
Taking $D$ at fixed flat coordinates yields
\[
 dt=-t\alpha-\sigma B_\xi,\qquad Dt=t|\alpha|^2 .
\]
In the second identity \eqref{eq:out} cancels the cross term.
Here $\log R=H_j+\log|x_j|+\frac12\log(1+t^2)$, so for
$|t|\le1/2$ we have
\begin{align*}
 D\log R
 &=\frac{t^2|\alpha|^2}{1+t^2}
       +\frac{1-t^2}{(1+t^2)^2}|t\alpha+\sigma B_\xi|^2\\
 &\ge c_0 A,\qquad A=t^2|\alpha|^2+\sigma^2|B_\xi|^2 .
\end{align*}
Indeed the two squared terms control their difference as well.
For $p=t^2/(1+t^2)^2$ we have $|dp|\le C|t|\sqrt A$ and
$|Dp|\le CA$. Thus for the two groups in \eqref{eq:potential}
the added term contributes at least
$\delta(c_*t^2-CA-C|t|\sqrt A)$ to $DF$, with $c_*>0$.
Young's inequality and a sufficiently small fixed $\delta$ give
\begin{equation}\label{eq:one}
 DF\ge c(t^2+\sigma^2|B_\xi|^2).
\end{equation}
Choose $\delta$ small enough for all these estimates and Lemma~\ref{lem:axes}.

Suppose now that $dZ$ does not vanish identically on any nonzero
invariant subspace of the source. On its orthogonal bundle with
monodromy $O_j$, let $M$ be the symmetric form with
$M(\xi,\xi)=|B_\xi|^2$. The orthogonal transformation law follows
by differentiating the affine law and using $H_i-H_j$.
Let $M_0$ be the $L^2(m)$ projection onto parallel forms. It is
positive definite. For any eigenspace of the parallel self-adjoint
map associated to $M_0$, the orthogonal projection $\Pi$ onto that
eigenspace is parallel and
\[
 \operatorname{tr}(\Pi M_0)=\int\operatorname{tr}(\Pi M)\,dm>0 .
\]
Indeed zero would force $dZ$ to vanish on that whole invariant
subspace. Since on this orthogonal bundle $D$ is self-adjoint with
parallel kernel, solve $DJ=M_0-M$ on symmetric forms.
Adding
\begin{equation}\label{eq:average}
 \eta\sigma^2 J(\xi,\xi)
\end{equation}
to $F$ for $0<\eta<c$ improves \eqref{eq:one} to
$DF_{\rm corrected}\ge c'(t^2+\sigma^2)$, since $\xi$ is flat
in the two-block calculation. For a line this just replaces the
squared norm in part by its mean. In the split model with one
quotient block this proves the required positivity near the
entire other axis.

\subsection{Three distinct scale characters}\label{sec:three}

There are now two quotient lines. In the nonsplit model take
$\kappa=1$. For the Taylor expansions we use parameters of both
signs. Conjugation by $\operatorname{diag}(\tau,1,1)$ or by
$\operatorname{diag}(\kappa\tau^2,\kappa\tau,1)$ makes sense for
every $\tau\ne0$. The matrices of the resulting representations
and the changes to $x$ coordinates are polynomial in $\tau$ and
extend through zero. Thus in the charts used here the potentials
and their $D$-images are jointly smooth across zero. At each quotient axis use coordinates $t,v$ measuring
the two other entries $X_i$ divided by the absolute value of the
entry on the axis, locally choosing representatives of fixed sign.
Use \eqref{eq:average} for the leaving term specified below.
Since its source is a line, this correction is a base function
times $\tau^2$ in the inner tube. Denote the corrected $D$-image
by $f$.

We verify that the quadratic part of $f$ at $(t,v,\tau)=(0,0,0)$
is positive definite. The constant and first spatial derivatives
are zero there by Lemma~\ref{lem:axes}, which also gives a positive
$v^2$ coefficient. The $tv$ term vanishes by evenness in the
coordinates at parameter zero. It suffices to check a lower bound
$c(t^2+\tau^2)$ on $v=0$ and the vanishing of the $\tau v$
coefficient. The bound will apply to both signs of $\tau$,
so in particular the linear $\tau$ coefficient is zero.

\begin{coordlemma}[Fixed coordinates for the variation]
For each fixed choice of centers, the $x$ coordinates identify the
smooth bundles for all $\tau$ with the same direct sum of diagonal
blocks. In these coordinates the uncorrected potential
\eqref{eq:potential} is independent of $\tau$. The parameter enters
its leafwise chain rule only through $dx_i$ and $Dx_i$, which are
polynomial in $\tau$ at fixed $(p,x)$.
\end{coordlemma}

\begin{proof}
The changes from $s$ to $x$ are triangular with identity diagonal.
The center equations in Section~\ref{sec:models} give the same
block diagonal transition matrices for every $\tau$. This identifies
smooth bundles, without identifying their flat connections.
The data $H_i,h_{IJ},\delta$ in \eqref{eq:potential} are fixed.
For the split model flat differentiation at fixed $s$ gives
$dx_0=-\tau\sum_j x_j\,dZ_{0j}$ and $dx_j=0$ for $j>0$, with
the same formulas for $D$ in place of $d$. In the nonsplit model
use \eqref{eq:shear} and its $D$ counterpart. Substituting
$\lambda=\mu=\tau$ proves the polynomial dependence in this case.
\end{proof}

Here is a common formula to track mixed terms. Write $F_{,i}$ and
$F_{,ij}$ for $x$ derivatives of \eqref{eq:potential}, and let
$d^p,D^p$ keep $x$ fixed. The chain rule gives
\[
 DF=D^p F+\sum_i\big(F_{,i} Dx_i+
     2\langle d^p F_{,i},dx_i\rangle\big)
     +\sum_{i,j}F_{,ij}\langle dx_i,dx_j\rangle .
\]
When taking the parameter derivative we hold the evaluation point
$p,x$ fixed. For each parameter we compute $dx_i,Dx_i$ by flat
differentiation at fixed $s$. Both derivatives vanish at zero
parameter. Thus each first-order entry $ij$ contributes to the first
variation exactly
\begin{equation}\label{eq:firstvariation}
 -x_j\big(F_{,i} DZ_{ij}+2\langle d^p F_{,i},dZ_{ij}\rangle\big).
\end{equation}
The correction \eqref{eq:average} is quadratic in $\tau$, and the
$02$ entry in the nonsplit model has order two. Normalize the
coordinate on the chosen axis to one at the point of evaluation.
The other coordinates are smooth positive multiples of $t,v$ at
fixed base point. If $i$ is outside the axis then $F_{,i}$ and
$d^p F_{,i}$ are divisible by $x_i$ by evenness, as is seen by
integrating their $x_i$ derivatives from zero. If $i$ is on the
axis then $F_{,i}=1/x_i$ and $d^p F_{,i}=0$ there.

\emph{Split model, axis $j$.}
Take $t=X_0/|X_j|$ and let $v$ correspond to the remaining quotient
line. On $v=0$ only the term $j$ to $0$ acts, giving the bound
just proved. In \eqref{eq:firstvariation} the term $j$ to $0$
is divisible by $t$, and the term from the other quotient line to
$0$ by $tv$. Thus the first variation is zero when $t=0$ for
every $v$, excluding $\tau v$.

\emph{Nonsplit model, axis $2$.}
Use \eqref{eq:out} for $Z_{12}$ and take $t=X_1/|X_2|$,
$v=X_0/|X_2|$. On $v=0$ compare to the calculation with only the
term $2$ to $1$, in the same $x$ coordinates. By \eqref{eq:shear},
$dx_0=O(|\tau t|+\tau^2)$. In the chain rule all terms linear
in $dx_0$ or $Dx_0$ vanish at $x_0=0$ by evenness in $x_0$.
The only extra contribution is $F_{,00}|dx_0|^2$, which is
$O((|\tau t|+\tau^2)^2)$ and preserves the bound after shrinking
the tube and the parameter range. In \eqref{eq:firstvariation}
the terms $2$ to $1$ and $1$ to $0$ are divisible by $t$ and $tv$
respectively. This excludes $\tau v$ even though $v=0$ need not
be an invariant plane here.

\emph{Nonsplit model, axis $1$.}
Here $t=X_0/|X_1|$, $v=X_2/|X_1|$. Use \eqref{eq:out} for
$Z_{01}$ and $DZ_{12}=0$. The plane $v=0$ is invariant and
the bound holds by the term $1$ to $0$. This term alone preserves
evenness in $v$. With $x$ fixed in the parameter variation,
the contribution of the term $2$ to $1$ to the first variation
of $DF$ at zero is
\[
 -2x_2\langle d^p F_{,1},dZ_{12}\rangle ,
\]
where $d^p$ differentiates in the base with $x$ fixed.
Indeed the $Dx_1$ variation is zero and products of two varying
differentials have order at least two. On the axis
$F=H_1+\log|x_1|$, so $d^p F_{,1}=0$ there. Thus the displayed
term is $O(|v|(|t|+|v|))$. This again excludes the $\tau v$ term.
Without $DZ_{12}=0$ the additional term
$-\tau x_2 F_{,1} DZ_{12}$ could contribute precisely such
a coefficient. This explains the extra invertibility requirement
on the line with character $a_1/a_2$.

The restriction of each quadratic part to $(t,\tau)$ is positive
definite by the two-variable bound, which already includes the
$t\tau$ coefficient. The only other term is a positive multiple
of $v^2$. The least eigenvalue has a positive uniform lower bound
in finitely many compact subcharts along the axes, and the cubic
remainder is bounded by $C(|t|+|v|+|\tau|)^3$. Taylor's formula gives $f\ge c'(t^2+v^2+\tau^2)$ in fixed
smaller tubes for all sufficiently small parameters.

\subsection{Equal scales in a nonsplit quotient}\label{sec:same}

Suppose $c_1=c_2$. Write $H=H_1=H_2$, choose \eqref{eq:out}
for $Z_{01}$ and take $DZ_{12}=0$. Near the projective line
of the group $\{1,2\}$ put
\[
 r=(x_1^2+x_2^2)^{1/2},\qquad u=x_1/r,\quad v=x_2/r,\quad
 t=e^{-H}x_0/r,\quad B_1=e^{-H}dZ_{01},\quad B_2=dZ_{12}.
\]
The two squared norms $|B_i|^2$ are global even when signs
change. The potential is
\[
 F=H+\log r+\tfrac12\log(1+t^2)
             +\delta\,\frac{t^2}{(1+t^2)^2}h_{\{0\},\{1,2\}} .
\]
Let $f_{\lambda,\mu}=DF$ in these coordinates. For $\mu=0$ the merged block has row $(Z_{01},0)$, so
$B_\xi=uB_1$. Thus \eqref{eq:one} before averaging gives
\[
 f_{\tau,0}\ge c(t^2+\tau^2u^2|B_1|^2).
\]
The factor $u^2$ is essential. For fixed $\kappa>0$ we claim
\begin{equation}\label{eq:equal}
 f_{\tau,\kappa\tau}=f_{\tau,0}
 +\kappa^2\tau^2 v^2(1-2u^2)|B_2|^2
 +O_\kappa((|t|+|\tau|)^3).
\end{equation}
Indeed put $\theta=d\log r$, $N=e^{-H}x_0$ and $\alpha=dH$.
Since $Dx_1=0$ and $dx_1=-\mu x_2 B_2$, direct differentiation gives
\[
 \theta=-\mu uvB_2,\qquad
 D\log r=\mu^2 v^2(1-2u^2)|B_2|^2 .
\]
In each compact subchart put
\[
 E=e^{-H}(dZ_{02}-Z_{12}dZ_{01}),\qquad
 E'=e^{-H}(DZ_{02}-Z_{12}DZ_{01})-2\langle\alpha,E\rangle .
\]
In the center equations the terms involving $b_{12}$ cancel in
the transformation of $dZ_{02}-Z_{12}dZ_{01}$, leaving the multiplier
$a_2^{-1}$. The same holds with $D$ in place of $d$. Thus $E$ and
$E'$ transform by the sign $O_2$ and their norms are bounded on $B$.
Using \eqref{eq:out} for the $01$ entry in \eqref{eq:shear} gives
\begin{align*}
 dN/r&=-t\alpha-\lambda uB_1+\lambda\mu vE,&
 DN/r&=t|\alpha|^2+\lambda\mu vE',\\
 dt&=dN/r-t\theta,&
 Dt&=DN/r-2\langle dN/r,\theta\rangle
                +t(|\theta|^2-D\log r).
\end{align*}
Here the flat derivatives are taken before comparing values at the
same $p,t,u,v$. Thus $dt$ and $Dt$ differ from their $\mu=0$
values by $O_\kappa(|t\tau|+\tau^2)$. Both old and new values
are $O_\kappa(|t|+|\tau|)$. For either of the last two summands
in $F$, write it as $a(p)\phi(t)$ with $\phi(0)=\phi'(0)=0$.
Its $D$-image is
\[
 \phi\,Da+2\phi'\langle da,dt\rangle+
 a\phi'\,Dt+a\phi''|dt|^2 .
\]
The first term does not change, the next two differences have a
factor $\phi'=O(|t|)$, and the difference of the squares has order
at least three. This proves \eqref{eq:equal} with a uniform remainder
since $u^2+v^2=1$ and finitely many compact subcharts suffice.

Put $b=\int|B_1|^2\,dm>0$ and $e=\int|B_2|^2\,dm>0$.
Solve $DJ_1=b-|B_1|^2$ and $DJ_2=e-|B_2|^2$, and add to $F$
\[
 \tau^2\big(\eta u^2 J_1+\kappa^2 v^2(1-2u^2)J_2\big),
 \qquad 0<\eta<c .
\]
The angular coefficients are global and their leafwise derivatives
of orders one and two are $O_\kappa(|\tau|)$ since the direction is
flat at zero parameter. The corrected $D$-image is at least
\[
 ct^2+\tau^2\big(\eta b u^2+\kappa^2 e v^2(1-2u^2)\big)
      -C_\kappa(|t|+|\tau|)^3.
\]
Here $\delta$ fixes the constant $c$ of \eqref{eq:one} at
$\mu=0$, before $\eta$ and $\kappa$ are chosen. With $\eta$
now fixed, take $\kappa>0$ so small that $2\kappa^2 e<\eta b/2$.
This fixes the remainder bound $C_\kappa$.
Since $v^2(1-2u^2)\ge v^2-2u^2$ and $u^2+v^2=1$, the coefficient
in parentheses is uniformly positive. Shrinking the tube and
then the parameter gives a positive lower bound times $t^2+\tau^2$.

\begin{proof}[Proof of Theorem~\ref{th:plane}]
The following table locates the sign estimates. In rows with a
compact section, $Q$ is the quotient by its line. For the last
four rows one also uses the initial potential of
Section~\ref{sec:models}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Case & Sign estimate\\
\hline
No compact leaf & Theorem~\ref{th:sign}\\
No invariant probability on $\PP(Q)$ & Section~\ref{sec:noprob}\\
One similarity block (including equal-scale split lines) & Section~\ref{sec:one}\\
Split lines of distinct scales & Section~\ref{sec:three}\\
Nonsplit quotient, $c_1\ne c_2$ & Section~\ref{sec:three}\\
Nonsplit quotient, $c_1=c_2$ & Section~\ref{sec:same}\\
\hline
\end{tabular}
\end{center}
Lemma~\ref{lem:action} proves the assertion about compact leaves.
If none exists, the same lemma and Theorem~\ref{th:sign} give
strict positivity for any prescribed base data. If a compact
section $K$ exists and the quotient admits no invariant projective
probability, Section~\ref{sec:local} gives the required metric.
In the remaining cases the potential of Section~\ref{sec:models}
with the local corrections above equals $\log|s_0|$ on $L$.
Its $D$-image has the quadratic bound at $K$ at parameter zero by
Lemma~\ref{lem:axes}. The estimates near every other axis, together
with compactness away from the axes, verify the last hypothesis
of Lemma~\ref{lem:jet}. That lemma supplies the correction at $K$
on the original base. The conjugations for positive parameters
intertwine flat transport over the identity of the base. Pullback
therefore gives the desired sign for $DP=3DF$ on the original
suspension. The choice of ordinary Laplacian for $d\ge3$ follows
from Theorem~\ref{th:rank}, and Lemma~\ref{lem:vol} proves the
dynamical conclusion.
\end{proof}

\subsection{Nonsplit examples}

Both scale patterns just treated occur for weakly hyperbolic
suspensions. We first give a useful test in any dimension.
In coordinates $[x:y]\in\PP(\R\oplus\R^r)$ suppose the action
contains
\[
 T[x:y]=[x:Ay],\qquad \|A\|<1 ,
\]
where $A$ is invertible, and its $C^1$ closure contains all
$S_b[x:y]=[x+by:y]$ for real rows $b$. At $o=[1:0]$ the iterates
of $T^{-1}$ expand every tangent direction. Elsewhere choose
representatives with $|y|=1$. A nonzero tangent has the form
$(u,w)$ with $w\perp y$. Choose $b$ with $by=-x$ and $u+bw\ne0$.
This is automatic for $w=0$ once $by=-x$, and otherwise one may
vary $b$ in the $w$ direction. After applying $T^jS_b$ and
normalizing, the first coordinate is zero and its derivative is
\[
 \frac{u+bw}{|A^j y|}.
\]
It grows in absolute value without bound. The coordinate
differential is uniformly bounded along the compact projective
hyperplane, using the local choices of sign. Choose $j$ to expand
the tangent by more than three in a fixed smooth metric, then
approximate $S_b$ by a group element to retain a factor greater
than two. Lemma~\ref{lem:projection} proves weak hyperbolicity.

For $r=2$, take the group generated by $T$ with
$A=\operatorname{diag}(1/2,q)$, $I+E_{01}$ and $I+E_{12}$,
where $E_{ij}$ is a matrix unit and $q=1/2$ or $1/4$.
It is realized over a closed oriented surface of genus three by
sending one generator in each handle to the indicated matrix and
the other to the identity. The commutator of the two unipotents
gives $I+E_{02}$. Conjugating the two resulting row translations
by $T^{-j}$ on the left and $T^j$ on the right gives steps
$2^{-j}$ and $q^j$ in the two row coordinates. Thus the test
applies. On the quotient by $\R e_0$, the nontrivial unipotent
induced by $I+E_{12}$ has a unique invariant line, also for every
nonzero power. Hence the quotient extension remains nonsplit on
every finite cover. The absolute characters coincide when $q=1/2$
and differ when $q=1/4$.

\section{An obstruction for a prescribed lifted metric}
\label{sec:obstacle}

The freedom to choose the base operator matters even for projective
actions with a contracting return accessible from every point. We give
an obstruction to the ordinary divergence inequality for a fixed lifted
metric. It does not imply the existence of an attractor.
For $n=2$ the suspension below has codimension one, so
\cite[Theorem~1]{KuosaII} excludes proper compact leafwise attractors
for a suitable normal metric with any prescribed leaf metric.
For the particular family of lifted metrics below we give a direct
argument in every rank at the end of the section.

\begin{theorem}\label{th:obstacle}
For each $n\ge2$ there is a weakly hyperbolic suspension with fiber
$\R P^{n-1}$ over a closed connected base of dimension $2n$, with a
unique compact leaf $C$ and a smooth family of base metrics $g_\varepsilon$
for $|\varepsilon|$ small, with the following properties.
\begin{enumerate}
\item For the lift of $g_0$, a smooth normal metric makes the ordinary
leafwise divergence of $X$ zero on $C$ and strictly positive off $C$.
\item For the lift of $g_\varepsilon$ with $\varepsilon\ne0$, every
smooth normal metric gives negative values of the ordinary leafwise
divergence of $X$ off $C$ in every neighborhood of $C$.
\end{enumerate}
The invariant line defining $C$ has no invariant complement even
after passage to a finite-index subgroup.
\end{theorem}

\begin{proof}
\emph{The suspension.}
Write $r=n-1$ and fix
\[
 H=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 \lambda=\frac{3+\sqrt5}{2},\qquad a=\log\lambda .
\]
Choose orthonormal eigenvectors $v_\pm$ with
$Hv_\pm=\lambda^{\pm1}v_\pm$ and put $\ell=v_+^{\mathsf T}$.
Let $B$ be the quotient of
$(\R^2)^r\times\R\times\R$ with coordinates $(z,t,\theta)$
by the transformations
\[
 U_k(z,t,\theta)=(z+k,t,\theta),\qquad
 T(z,t,\theta)=(Hz,t+1,\theta),\qquad
 \theta\longmapsto\theta+2\pi ,
\]
where $k\in(\mathbb Z^2)^r$ and $H$ acts on all $r$ factors.
This is a torus mapping torus times a circle.
In homogeneous coordinates $[x:y]$, with $x\in\R$ and $y\in\R^r$
a column, use the action
\begin{equation}\label{eq:ob-action}
 U_k[x:y]=[x+b(k)y:y],\qquad T[x:y]=[\lambda x:y],
 \qquad b(k)=(\ell k_1,\ldots,\ell k_r).
\end{equation}
The circle generator acts trivially. The relation
$TU_kT^{-1}=U_{Hk}$ holds since $b(Hk)=\lambda b(k)$.

The point $o=[1:0]$ is fixed. For $y\ne0$ some $b(k)y\ne0$, and the
powers of $U_k$ give infinitely many distinct points. This proves
uniqueness of the compact leaf. Every complement to the fixed line
is a graph $x=b_0y$, moved by any nonzero row translation. Every
finite-index subgroup contains a positive power of each translation.
In the chart $[1:y]$ the map $T$ contracts by $\lambda^{-1}$.
Starting from any point, one can arrange $x\ne0$ using at most
one translation, after which
iteration of $T$ reaches the interior of a small contracting ball
around $o$.

Here $T$ acts projectively with $A=\lambda^{-1}I$ in the test
at the end of Section~\ref{sec:estimates}. The rows $b(k)$
contain a full lattice, since one can choose a lattice vector with
nonzero $\ell$-value separately in each factor. Conjugation by
$T^{-j}$ scales that lattice by $\lambda^{-j}$. Hence the closure
contains all real row translations and the test proves weak
hyperbolicity.

\emph{The forced first derivative.}
For a base Laplacian $D$ lifted to the suspension, suppose a smooth
normal density gives $DP\ge0$ near $C$. A deck transformation
$\gamma$ acts linearly by $(x,y)\mapsto(sx+by,y)$ with $s>0$.
Near $o$ its transverse Jacobian is $s/(s+by)^n$, by differentiating
$y\mapsto y/(s+by)$. In the chart $[1:y]$ the negative logarithm
$P$ of the density coefficient thus satisfies
\[
 P\left(\gamma p,\frac{y}{s+by}\right)
   =P(p,y)+\log s-n\log(s+by)
\]
for a base point $p$ on the universal cover.
At $y=0$ the change is constant in $p$, so the gradient on $C$ is
global. The integral of $DP|_C$ over this compact leaf vanishes,
forcing $DP(p,0)=0$. Nonnegativity near $C$ now implies
$\partial_y(DP)(p,0)=0$. The coefficients of $D$ are independent
of $y$, so differentiating the transformation law shows that the row
$Z(p)=-n^{-1}\partial_y P(p,0)$ satisfies
\begin{equation}\label{eq:ob-centre}
 DZ=0,\qquad Z(\gamma p)=s Z(p)+b .
\end{equation}

\emph{Failure of the affine equation.}
The fields $\partial_t,\partial_\theta$ and
$V_{j,\pm}=e^{\pm at}v_\pm^{(j)}$ form a global frame on $B$, where
$v_\pm^{(j)}$ is constant in the $j$th torus factor. All are divergence
free for the density $dz\,dt\,d\theta$, which assigns volume one to
the frame. For $|\varepsilon|<a$ define the inverse metric in the
first four directions $\partial_t,\partial_\theta,V_{1,+},V_{1,-}$
by the matrix
\[
 \begin{pmatrix}
  1&0&0&0\\
  0&a^2&\varepsilon\sin\theta&0\\
  0&\varepsilon\sin\theta&1&0\\
  0&0&0&(a^2-\varepsilon^2\sin^2\theta)^{-1}
 \end{pmatrix}
\]
and use the identity in the remaining directions with no cross terms.
This matrix is positive definite of determinant one. Thus the volume
density is unchanged and, writing $E_i$ for the frame fields,
\[
 D_\varepsilon f=\Delta_{g_\varepsilon} f
      =\sum_{i,j}E_i(g_\varepsilon^{ij} E_j f).
\]
The row $Z_0=(\ell z_1,\ldots,\ell z_r)$ has the transformation law
in \eqref{eq:ob-centre}. The only nonzero frame derivative of its
first component is $V_{1,+}(\ell z_1)=e^{at}$. Hence
\[
 D_\varepsilon(\ell z_1)=\varepsilon e^{at}\cos\theta,\qquad
 D_\varepsilon h=0,\qquad h=e^{-at}\cos\theta .
\]
For the last identity the two pure derivatives in $t,\theta$ cancel
and the mixed terms vanish.

If \eqref{eq:ob-centre} held for $D_\varepsilon$, then
$u=Z_1-\ell z_1$ and $h$ would transform by reciprocal constant
factors under every deck transformation. Consequently
$h\nabla u-u\nabla h$ descends to $B$. Integrating its divergence
gives
\[
 0=\int_B(hD_\varepsilon u-uD_\varepsilon h)\,d\operatorname{vol}_{g_\varepsilon}
  =-\varepsilon\int_B\cos^2\theta\,d\operatorname{vol}_{g_\varepsilon},
\]
a contradiction if $\varepsilon\ne0$. Thus $D_\varepsilon P$ has
negative values in every neighborhood of $C$. By continuity such
values occur off $C$ as well.

\emph{A metric at the central parameter.}
For $\varepsilon=0$ choose $R>0$ with $R^{-2}<2a^2$. The quadratic
form
\[
 Q_p(x,y)=(x-Z_0(p)y)^2+R^2e^{2at}|y|^2
\]
is preserved by the diagonal translations in \eqref{eq:ob-action}
and multiplied by $\lambda^2$ under the diagonal action of $T$.
Its angular metric therefore descends. The determinant of the form
has square root $R^r e^{rat}$, so, up to a plaque constant,
\[
 P=\tfrac n2\log Q_p(x,y)-r(\log R+at).
\]
Since $D_0t=0$, this gives $D_0P=0$ on $C$. For $y\ne0$ put
$s=(x-Z_0(p)y)/(R e^{at}|y|)$, keeping $x,y$ fixed along the plaque.
Then $\partial_t s=-as$ and $V_{j,+}s=-y_j/(R|y|)$, with the
remaining derivatives zero. Thus
\[
 D_0s=a^2s,\qquad |\nabla s|^2=a^2s^2+R^{-2}.
\]
Applying the chain rule to $\tfrac12\log(1+s^2)$ gives
\[
 \frac1nD_0P=
 \frac{R^{-2}+(2a^2-R^{-2})s^2}{(1+s^2)^2}>0 .
\]
The ordinary leafwise divergence is $D_0P/r$, which proves the first
assertion and completes the proof.
\end{proof}

In particular Lemma~\ref{lem:vol} applies at $\varepsilon=0$. The
action is the same at every parameter. The obstruction for nonzero
$\varepsilon$ concerns the sign condition with the prescribed lift,
even for arbitrarily small smooth changes of the base metric.
For $n=3$ this is a six-dimensional base with the single similarity
block of Section~\ref{sec:one}. In this example $h$ is a nonzero
kernel section for the line with character $s^{-1}$, dual to the
line on which the difference of two centers takes values.
By the transpose relation and index zero in the proof of
Theorem~\ref{th:rank}, the ordinary Laplacian on the line with
character $s$ also has nontrivial kernel. Indeed $e^{at}\cos\theta$
is a kernel section by the same calculation as for $h$.
Since $Q^*$ is a sum of copies of this line after normalizing
the action to fix the invariant line pointwise, $D_{Q^*}$ fails
to be invertible throughout the family. At zero the obstruction
pairing vanishes and $Z_0$ solves the equation anyway.

\paragraph{A weight for the same lifted metrics.}
In this example, for every $n\ge2$ a single smooth positive weight
works for all sufficiently small $|\varepsilon|$, keeping the
prescribed lift of $g_\varepsilon$. Put
\[
 v=\tfrac12(\cos^3\theta-3\cos\theta),\qquad
 A=1+\tfrac32\sin^2\theta,\qquad w=A^{-4/3}.
\]
Write $D_{\varepsilon,w}$ for the operator with density
$w\,d\operatorname{vol}_{g_\varepsilon}$. The extra first-order term is
\[
 D_{\varepsilon,w}-D_\varepsilon
   =(\log w)'(a^2\partial_\theta+\varepsilon\sin\theta\,V_{1,+}).
\]
In particular $D_{\varepsilon,w}t=0$. Replace the first component
of $Z_0$ by $\ell z_1+\varepsilon a^{-2} e^{at}v$, leaving the
others unchanged. The resulting row $Z$ still transforms as in
\eqref{eq:ob-centre}. Its first component satisfies
\[
 D_{\varepsilon,w}Z_1=\varepsilon e^{at}
   \bigl(\cos\theta+v''+v+(\log w)'(\sin\theta+v')\bigr)=0 .
\]
Indeed $v'=\tfrac32\sin^3\theta$, so the first three terms in
parentheses sum to $4\sin^2\theta\cos\theta$ and the last is its
negative. All other components are also harmonic.

Use $Z$ in place of $Z_0$ in the quadratic form above, with the
same $R$. In the chart $[1:y]$ the resulting potential satisfies
$P(p,0)=-r(\log R+at)$ up to a constant and
$\partial_yP(p,0)=-nZ(p)$. Thus $D_{\varepsilon,w}P$ and its first
normal derivative vanish on $C$. At $\varepsilon=0$ the weight does
not affect the calculation above since $P$ is independent of
$\theta$. Write $f_\varepsilon=D_{\varepsilon,w}P/n$ for the
resulting smooth family. The displayed formula for $D_0P/n$ gives
\[
 \tfrac12\,\partial_y^2 f_0(p,0)[y,y]
   =(2a^2-R^{-2})R^2e^{2at}|y|^2 .
\]
On finitely many compact subcharts covering $C$, the normal
Hessians along $C$ differ from those at zero by $O(|\varepsilon|)$
uniformly, and the third normal derivatives are uniformly bounded
in a fixed tube. The positive lower bound for the quadratic forms
on unit vectors therefore persists for small $|\varepsilon|$.
Taylor's formula gives strict positivity in a fixed smaller
punctured tube. Positivity persists on its compact exterior by
continuity.
Lemma~\ref{lem:vol} therefore excludes proper compact leafwise
attractors for these choices of normal metric.


\begin{thebibliography}{99}

\bibitem{Alvarez}
S.~Alvarez,
\href{https://doi.org/10.1016/j.crma.2012.06.010}{Discretization of harmonic
measures for foliated bundles}, C. R. Math. Acad. Sci. Paris
\textbf{350} (2012), 621--626.

\bibitem{Aoun}
R.~Aoun and C.~Sert,
\href{https://doi.org/10.1215/00127094-2024-0056}{Stationary probability
measures on projective spaces 2: the critical case},
Duke Math. J. \textbf{174} (2025), 1407--1430.

\bibitem{Aronszajn}
N.~Aronszajn,
\href{https://sites.math.washington.edu/~blwilson/Nodal/Aronszajn.pdf}{A unique
continuation theorem for solutions of elliptic partial differential
equations or inequalities of second order}, J. Math. Pures Appl. (9)
\textbf{36} (1957), 235--249.

\bibitem{AS}
M.~F.~Atiyah and I.~M.~Singer,
\href{https://doi.org/10.1007/BF02684885}{Index theory for skew-adjoint
Fredholm operators}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{37} (1969), 5--26.

\bibitem{AMR}
C.~Auderset, C.~Mazza and E.~A.~Ruh,
\href{https://doi.org/10.1016/j.jmva.2004.01.007}{Angular Gaussian
and Cauchy estimation}, J. Multivariate Anal. \textbf{93} (2005),
180--197.

\bibitem{BLM}
C.~Bonatti, R.~Langevin and R.~Moussu,
\href{https://doi.org/10.1007/BF02699493}{Feuilletages de
$\mathbb{C}P(n)$ : de l'holonomie hyperbolique pour les minimaux
exceptionnels},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{75} (1992), 123--134.

\bibitem{CG}
C.~Canales Gonz\'alez,
\href{https://doi.org/10.5802/aif.3139}{Levi-flat hypersurfaces and
their complement in complex surfaces},
Ann. Inst. Fourier (Grenoble) \textbf{67} (2017), 2423--2462.

\bibitem{CM}
S.~E.~Cappell and E.~Y.~Miller,
\href{https://doi.org/10.1002/cpa.20307}{Complex-valued analytic
torsion for flat bundles and for holomorphic bundles with
$(1,1)$ connections}, Comm. Pure Appl. Math. \textbf{63} (2010), 133--202.
We use the numbering of the
\href{https://arxiv.org/abs/0810.4833}{arXiv preprint}.

\bibitem{Cornulier}
Y.~de Cornulier,
\href{https://www.normalesup.org/~cornulier/invmean.pdf}{Invariant
probabilities on projective spaces}, note, April 5, 2004.

\bibitem{DD}
J.~Daniel and B.~Deroin,
\href{https://doi.org/10.4310/MRL.2019.v26.n2.a6}{Lyapunov exponents
of the Brownian motion on a K\"ahler manifold},
Math. Res. Lett. \textbf{26} (2019), 501--536.
We use the numbering of the
\href{https://arxiv.org/abs/1702.02551}{arXiv preprint}.

\bibitem{DK}
B.~Deroin and V.~Kleptsyn,
\href{https://doi.org/10.1007/s00039-007-0606-y}{Random conformal
dynamical systems}, Geom. Funct. Anal. \textbf{17} (2007), 1043--1105.
We use the numbering of the
\href{https://arxiv.org/abs/math/0506204v1}{arXiv preprint}.

\bibitem{FK}
H.~Furstenberg and Y.~Kifer,
\href{https://doi.org/10.1007/BF02760620}{Random matrix products and
measures on projective spaces}, Israel J. Math. \textbf{46} (1983), 12--32.

\bibitem{Ga}
L.~Garnett,
\href{https://doi.org/10.1016/0022-1236(83)90015-0}{Foliations, the
ergodic theorem and Brownian motion}, J. Funct. Anal. \textbf{51}
(1983), 285--311.

\bibitem{GK}
A.~Gorodetski and V.~Kleptsyn,
\href{https://doi.org/10.56994/JAMR.004.001.001}{Non-stationary version
of Furstenberg's theorem on random matrix products},
J. Assoc. Math. Res. \textbf{4} (2026), 1--41.
We refer to the \href{https://arxiv.org/abs/2210.03805}{preprint}.

\bibitem{Hennion}
H.~Hennion,
\href{https://doi.org/10.1007/BF00535004}{Loi des grands nombres
et perturbations pour des produits r\'eductibles de matrices
al\'eatoires ind\'ependantes},
Z. Wahrscheinlichkeitstheorie verw. Gebiete \textbf{67} (1984), 265--278.

\bibitem{Hurder}
S.~Hurder,
\href{https://homepages.math.uic.edu/~hurder/papers/58manuscript.pdf}{Foliation
geometry/topology problem set}, updated December 6, 2003,
hyperlinks added July 7, 2013, pp.~8--9, Problem~4.4.

\bibitem{KuosaI}
N.~Kuosa, \emph{Leafwise contraction fields without attracting
equilibria}, unpublished companion manuscript.

\bibitem{KuosaII}
N.~Kuosa, \emph{Weak hyperbolicity and compact leafwise attractors},
unpublished companion manuscript.

\bibitem{Langevin}
R.~Langevin,
\href{https://doi.org/10.1090/conm/161/01492}{A list of questions
about foliations}, in \emph{Differential Topology, Foliations,
and Group Actions} (Rio de Janeiro, 1992), Contemp. Math.
\textbf{161}, Amer. Math. Soc., Providence, RI, 1994, 59--80.
Question D.1.1 appears on p.~6 of the
\href{https://www.foliations.org/surveys/FoliationProblems1992.pdf}{online version}.

\bibitem{LR}
R.~Langevin and H.~Rosenberg,
\href{https://doi.org/10.24033/bsmf.2184}{Quand deux sous-vari\'et\'es
sont forc\'ees par leur g\'eom\'etrie \`a se rencontrer},
Bull. Soc. Math. France \textbf{120} (1992), 227--235.

\bibitem{Moser}
J.~Moser,
\href{https://doi.org/10.1002/cpa.3160140329}{On Harnack's theorem
for elliptic differential equations}, Comm. Pure Appl. Math.
\textbf{14} (1961), 577--591.

\bibitem{PSS}
R.~Prohaska, C.~Sert and R.~Shi,
\href{https://doi.org/10.1017/fms.2023.56}{Expanding measures:
random walks and rigidity on homogeneous spaces},
Forum Math. Sigma \textbf{11} (2023), e59.

\bibitem{Shen}
S.~Shen,
\href{https://doi.org/10.1093/imrn/rnab335}{Complex valued analytic
torsion and dynamical zeta function on locally symmetric spaces},
Int. Math. Res. Not. IMRN (2023), 3676--3745.
We refer to the \href{https://arxiv.org/abs/2009.03427}{preprint}.

\bibitem{Tyler}
D.~E.~Tyler,
\href{https://doi.org/10.1214/aos/1176350263}{A distribution-free
$M$-estimator of multivariate scatter}, Ann. Statist. \textbf{15}
(1987), 234--251.

\bibitem{Uhlenbeck}
K.~Uhlenbeck,
\href{https://doi.org/10.2307/2374041}{Generic properties of eigenfunctions},
Amer. J. Math. \textbf{98} (1976), 1059--1078.

\bibitem{Zelditch}
S.~Zelditch,
\href{https://doi.org/10.5802/aif.1219}{On the generic spectrum of
a Riemannian cover}, Ann. Inst. Fourier (Grenoble)
\textbf{40} (1990), 407--442.

\end{thebibliography}
\end{document}